\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools}
\usepackage[margin=1.08in]{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage{enumitem}
\setlist{topsep=4pt,itemsep=3pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{principal}{Theorem}

\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}
\newtheorem{question}{Question}[section]
\newcommand{\bb}{\mathfrak b}
\newcommand{\sspl}{\mathfrak s}
\newcommand{\cc}{\mathfrak c}
\newcommand{\aaad}{\mathfrak a}
\newcommand{\fin}{\mathrm{Fin}}
\newcommand{\cl}{\operatorname{CL}}
\newcommand{\cf}{\operatorname{cf}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Pow}{\mathcal P}
\newcommand{\E}{\mathcal E}
\newcommand{\A}{\mathcal A}

\newcommand{\nh}{\mathfrak n(\omega^*)}
\newcommand{\pc}{P_{\mathfrak c}}
\newcommand{\cI}{\mathcal I}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\zlong}{0^{\mathrm{long}}}
\newcommand{\ed}{\mathrm{ED}_{\mathrm{fin}}}
\newcommand{\cof}{\operatorname{cof}}
\newcommand{\otp}{\operatorname{otp}}
\newcommand{\acc}{\operatorname{acc}}
\hypersetup{pdftitle={Cardinal Conditions for MAD Families with Pseudocompact Hyperspaces},pdfauthor={Haoxuan Ye}}
\title{Cardinal Conditions for MAD Families\\with Pseudocompact Hyperspaces}
\author{Haoxuan Ye}
\date{26 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We study when a maximal almost disjoint family on $\omega$ can have a pseudocompact Vietoris hyperspace over its Isbell--Mr\'owka space. Such a family exists when the splitting number $\sspl$ equals the continuum. Our criteria in terms of $\sspl$ and the bounding number $\bb$ give a family of size continuum whenever $\sspl<\aleph_\omega$. Together these results yield existence whenever the continuum is at most $\aleph_{\omega+1}$. The families obtained by the splitting-tree construction can also be made completely separable.

If no such family of size continuum exists, then $\zlong$ exists. In particular, for each ordinal $\alpha$ there is then an inner model with at least $\alpha$ measurable cardinals. We also obtain a Woodin cardinal in an inner model if failure occurs with $\bb<\sspl\le\aleph_{\bb}$ and $\bb$ below the first fixed point of the aleph function. The proof characterizes the countable sets needed in the construction by a guessing condition at regular cardinals.
\end{abstract}

\section{Introduction}
A family of infinite subsets of $\omega$ is almost disjoint (AD) if any two distinct members have finite intersection. We use MAD for an infinite such family maximal under inclusion. For a MAD family $\A$, let $\Psi(\A)$ denote its Isbell--Mr\'owka space. Write $\cl(X)$ for the space of all nonempty closed subsets of $X$ with the Vietoris topology. A space is pseudocompact if every continuous real-valued function on it is bounded.

\begin{definition}[The two existence statements]\label{goals}
Let $\cc=2^{\aleph_0}$.
\begin{description}[leftmargin=2.8em,labelwidth=2.1em,labelsep=.7em,align=left,font=\normalfont]
\item[$P$] There exists an infinite MAD family $\A$ on $\omega$ such that $\cl(\Psi(\A))$ is pseudocompact.
\item[$\pc$] There exists such a family $\A$ with $|\A|=\cc$.
\end{description}
\end{definition}
The ZFC existence question for $P$ is open. In particular, to refute $P$ one must rule out witnesses of every infinite size. We use $\sspl$ for the splitting number and $\bb$ for the bounding number. Let $H_\theta(\rho)$ mean that there is a family of at most $\rho$ countable subsets of $\rho$ such that each $\theta$-element subset of $\rho$ meets some member infinitely. Write $\nh$ for the least size of a cover of $\omega^*=\beta\omega\setminus\omega$ by nowhere dense sets.

\subsection{Existence results}
\begin{principal}\label{thmA}
\leavevmode
\begin{enumerate}[label=(\alph*),topsep=2pt,itemsep=1pt]
\item\label{thmA-equal} If $\sspl=\bb$, then $\pc$ holds.
\item\label{thmA-strict} If $\sspl<\bb$ and $H_\theta(\sspl)$ holds for some infinite cardinal $\theta\le\sspl$ with $\theta<\nh$, then $\pc$ holds.
\end{enumerate}
\end{principal}
\begin{principal}\label{thmB}
Suppose $\bb<\sspl$. If there is an infinite $\theta<\bb$ such that $H_\theta(\rho)$ holds at every cardinal $\bb\le\rho<\sspl$, then $\pc$ holds.
\end{principal}
\begin{principal}\label{thmC}
If $\sspl=\cc$, then $P$ holds.
\end{principal}
Theorems~\ref{thmA} and~\ref{thmB} use one construction. In Theorem~\ref{thmA}\ref{thmA-strict} the only use of $H_\theta(\sspl)$ is in Lemma~\ref{badblock}, to split positive sets for the ideal of bounded block width. At equality Lemma~\ref{positivecuts} suffices. Theorem~\ref{thmC} uses an independent argument with ultrafilters. It gives $\pc$ if also $\aaad=\cc$, where $\aaad$ is the least size of a MAD family.

For $\bb<\sspl$ the proof needs to detect a set of coordinates \emph{before its supremum}. The following version of the guessing condition of \cite[Section~7]{cs} uses the cardinal at which the sequence of countable sets is indexed. We write $E^\nu_\kappa=\{\delta<\nu:\cf\delta=\kappa\}$. A club is a closed unbounded set.
\par\smallskip\noindent\textbf{The guessing condition.}
For regular cardinals $\omega<\kappa<\nu$, let $G_\kappa(\nu)$ assert that there are countable sets $D_\xi\subseteq\nu$ for $\xi<\nu$ and a club $F\subseteq\nu$ such that
\[
 \delta\in F\cap E^\nu_\kappa,\quad X\subseteq\delta,\quad
 \sup X=\delta,\quad\otp X=\kappa
 \quad\Longrightarrow\quad
 (\exists\xi<\delta)\ |X\cap D_\xi|=\aleph_0 .
\]
Here $\otp$ denotes increasing order type. In particular $G(\chi)$ in \cite{cs} is $G_{\omega_1}(\chi^+)$ in our notation.

\begin{principal}\label{thmD}
Suppose $\bb<\sspl$. If $G_{\bb}(\nu)$ holds for every regular $\nu$ with $\bb<\nu\le\sspl$, then $\pc$ holds. In particular, if $\bb=\aleph_1$ and $\sspl=\aleph_{\omega+n}$ for $1\le n<\omega$, it suffices that $G_{\omega_1}(\aleph_{\omega+1})$ hold.
\end{principal}
The first hypothesis on guessing characterizes the schedules of tests used in this proof (Theorem~\ref{exact}). Corollary~\ref{critical-regular} reduces the cardinals to be checked. We do not know whether the criterion is necessary for $\pc$.

\begin{principal}\label{thmE}
Let $\Phi$ be the least ordinal with $\aleph_\Phi=\Phi$. Suppose
\[
   \bb<\Phi,\qquad \bb<\sspl\le\aleph_{\bb}.
\]
If $\square^*_\lambda$ holds for every singular cardinal $\bb<\lambda<\sspl$, then $\pc$ holds. It suffices to assume $G_{\bb}(\lambda^+)$ at these same predecessors.
\end{principal}
Here $\square^*_\lambda$ is weak square, with lists of at most $\lambda$ clubs of order type at most $\lambda$ coherent at accumulation points. The index in $\aleph_{\bb}$ is the initial ordinal $\bb$. For instance, if $\bb=\aleph_2$, the upper endpoint is $\aleph_{\omega_2}$. No meeting hypothesis at $\aleph_{\omega_1}$ is required in this example.

The witnesses in Theorems~\ref{thmA}, \ref{thmB}, \ref{thmD} and \ref{thmE} can simultaneously be completely separable. This means that every set outside the ideal generated by the family and the finite sets contains a member of the family. Section~\ref{simultaneous} proves a stronger statement for finite lists of sets, allowing a separate block sequence for each set.

\subsection{Consequences and lower bounds}
\begin{corollary}\label{headline}
If $\sspl<\aleph_\omega$, then $\pc$ holds. If $\sspl\le\bb$ and $\sspl<\aleph_{\omega_1}$, then $\pc$ holds. If $\cc\le\aleph_{\omega+1}$, then $P$ holds.
\end{corollary}
\begin{corollary}\label{endpt}
Suppose $\bb>\aleph_1$ and $\sspl<\aleph_{\omega_1\cdot2}$. If $H_{\omega_1}(\aleph_{\omega_1})$ holds, then $\pc$ holds. In particular, this one meeting hypothesis suffices when $\sspl=\aleph_{\omega_1}\le\bb$.
\end{corollary}
\begin{corollary}\label{square-range}
Assume $G_{\omega_1}(\aleph_{\omega+1})$, as follows for instance from $\square^*_{\aleph_\omega}$. Then $\sspl<\aleph_{\omega\cdot2}$ implies $\pc$, and $\cc\le\aleph_{\omega\cdot2+1}$ implies $P$.
\end{corollary}
The index $\omega\cdot2$ here is countable. The index $\omega_1\cdot2$ in Corollary~\ref{endpt} has cofinality $\omega_1$.

In Koepke's terminology $\zlong$ exists if and only if there is an iterable premouse over the empty predicate which is not short \cite[Definition~2.13]{koepke}. An inner model below is a transitive proper class model of ZFC containing all ordinals.
\begin{principal}\label{thmF}
If $\pc$ fails, then $\zlong$ exists. Consequently, for each ordinal $\alpha$ there is an inner model with at least $\alpha$ measurable cardinals. If moreover $\bb<\Phi$ and $\bb<\sspl\le\aleph_{\bb}$, there is an inner model with a Woodin cardinal.
\end{principal}
The inner model in the second sentence may depend on $\alpha$. These implications apply in particular to $\neg P$. Proposition~\ref{countable-obstruction} also gives a lower bound on $\cof([\eta]^\omega,\subseteq)$ at a singular cardinal $\eta<\sspl$ if there is no inner model with a Woodin cardinal. The consistency of $\neg P$ remains open.
\begin{corollary}\label{inner-bounds}
If $\pc$ fails and either $\sspl<\aleph_{\omega_1}$ or $\bb<\sspl=\aleph_{\omega_1}$, then there is an inner model with a Woodin cardinal. The same conclusion follows from $\neg P$ and $\cc\le\aleph_{\omega_1+1}$.
\end{corollary}
The last assertion concerns $P$ because the case $\sspl=\cc$ can use a small MAD family. For the unrestricted bound in Theorem~\ref{thmF}, already two measurable cardinals in an inner model give $0^\dagger$, the sharp for the one-measure model \cite[Theorem~1.9]{zero-dagger}.

\subsection{Comparison and plan}
\begin{center}
\begin{minipage}{\linewidth}
\refstepcounter{table}\label{regions}
\centering\small
\textbf{Table \thetable. Sufficient conditions and the size of the witness.}\par\smallskip
\setlength{\tabcolsep}{5pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{|p{.45\linewidth}|c|p{.32\linewidth}|}
\hline
\textbf{Hypothesis} & \textbf{Result} & \textbf{Source}\\ \hline
$\aaad<\sspl$ & $P$ & Corral--Rodrigues \cite{fi}\\ \hline
$\mathfrak{ap}=\cc$ & $\pc$ & Corral--Rodrigues \cite{examples}\\ \hline
$\diamondsuit(\bb)$ & $P$ & Corral--Rodrigues \cite{examples}\\ \hline
$\bb=\cc$ & $\pc$ & Rodrigues--Ynone \cite{ry}\\ \hline
($\sspl\le\bb<\cc$ and $\sspl<\delta$) or $w\le\delta<\bb$ & $\pc$ & Ye \cite{ye}\\ \hline
$\operatorname{cov}(\mathfrak D_{\rm fin})<\sspl$ & $\pc$ & Ye \cite{obstacles}\\ \hline
$\sspl=\bb$, at every height & $\pc$ & Ye \cite{ye} for $\bb<\cc$, Theorem~\ref{thmA}\ref{thmA-equal} here\\ \hline
$\sspl<\bb$ with $H_\theta(\sspl)$ for $\theta<\nh$ & $\pc$ & Theorem~\ref{thmA}\ref{thmA-strict}\\ \hline
$\bb<\sspl$ with the meeting or guessing hypotheses & $\pc$ & Theorems~\ref{thmB} and~\ref{thmD}\\ \hline
$\bb<\Phi$, $\bb<\sspl\le\aleph_{\bb}$, weak square at the intervening singulars & $\pc$ & Theorem~\ref{thmE}\\ \hline
$\sspl=\cc$ & $P$ & Theorem~\ref{thmC}\\ \hline
$\sspl<\aleph_\omega$, or $\sspl\le\bb$ and $\sspl<\aleph_{\omega_1}$ & $\pc$ & Corollary~\ref{headline}\\ \hline
$\cc\le\aleph_{\omega+1}$ & $P$ & Corollary~\ref{headline}\\ \hline
$G_{\omega_1}(\aleph_{\omega+1})$ and $\sspl<\aleph_{\omega\cdot2}$ & $\pc$ & Corollary~\ref{square-range}\\ \hline
$\zlong$ does not exist & $\pc$ & Theorem~\ref{thmF}\\ \hline
No inner model with a Woodin cardinal and \mbox{$\cc\le\aleph_{\omega_1+1}$} & $P$ & Corollary~\ref{inner-bounds}\\ \hline
\end{tabular}
\end{minipage}
\end{center}

Each entry records what the indicated result supplies under the hypothesis in its row. In the first row the witness has size $\aaad$, the least size of an infinite MAD family \cite[Corollary~3.2]{fi}. The principle $\diamondsuit(\bb)$ gives a witness of size $\aleph_1$ \cite{examples}. Under $\bb=\cc$, every infinite AD family of size less than $\cc$ extends to a pseudocompact MAD family \cite{ry}, necessarily of size $\cc$ since $\bb\le\aaad$. The other cardinal characteristics in the table are specified in Section~\ref{prelim}.

Sections~\ref{prelim}--\ref{blocklemmas} give the topological criteria, the arithmetic of meeting families and the selection lemmas. Section~\ref{construction} reduces the construction to two properties. Sections~\ref{rowcase}--\ref{early} verify them. The independent proof of Theorem~\ref{thmC} in Section~\ref{regular} can be read immediately after Section~\ref{prelim}. Sections~\ref{consequences}--\ref{lower} prove the consequences, including the description by ladder systems in Section~\ref{ladders}. Section~\ref{limits} identifies the first cases left open by these arguments.

\section{Preliminaries}\label{prelim}

\subsection{The Vietoris topology and two criteria for accumulation}
An infinite AD family $\A$ is maximal exactly when every infinite subset of $\omega$ has infinite intersection with some $a\in\A$. In $\Psi(\A)=\omega\cup\A$ the integers are isolated and the sets $\{a\}\cup(a\setminus F)$, for finite $F\subseteq\omega$, form a base at $a$. For open $U_1,\ldots,U_m\subseteq X$, a basic Vietoris neighbourhood in $\cl(X)$ consists of the nonempty closed sets contained in $\bigcup_{i=1}^m U_i$ and meeting every $U_i$.

A \emph{block sequence} $C=(C_n)_{n<\omega}$ consists of pairwise disjoint nonempty finite subsets of $\omega$. The hyperspace $\cl(\Psi(\A))$ is pseudocompact exactly when every block sequence has an accumulation point \cite[Proposition~2.1]{rt,ghrtt}. Put
\[
   \tr_C(a)=\{n:C_n\cap a\ne\varnothing\},\qquad M_C(X)=\{n:C_n\subseteq X\}.
\]
Write $a\subseteq^*X$ if $a\setminus X$ is finite. A family of subsets of $\omega$ has the \emph{strong finite intersection property} if the intersection of each finite subfamily is infinite.

\begin{lemma}[Finite intersections]\label{finite-certificate}
Let $\varnothing\ne K\subseteq\A$. Then $K$ is an accumulation point of $C$ if and only if the family below has the strong finite intersection property.
\[
\{\tr_C(a):a\in K\}\ \cup\
\{M_C(X): X\subseteq\omega,\ (\forall a\in K)\ a\subseteq^*X\}.
\]
\end{lemma}
\begin{proof}
If $a\subseteq^*X$ for every $a\in K$, then $K\cup X$ is open in $\Psi(\A)$. Require a block to lie in $K\cup X$ and to hit $\{a\}\cup a$ for each of finitely many $a\in K$. Accumulation gives infinitely many such blocks. Several upper requirements can be combined by intersecting their sets $X$.

Conversely, let $\langle U_1,\ldots,U_m\rangle$ be a neighbourhood of $K$. Put $X=\omega\cap\bigcup_iU_i$ and choose $a_i\in K\cap U_i$. Then $a\subseteq^*X$ for all $a\in K$, and $a_i\setminus U_i$ is finite. Infinitely many blocks lie in $X$ and meet each $a_i$. Only finitely many meet any of the sets $a_i\setminus U_i$, so infinitely many lie in the given neighbourhood.
\end{proof}

For a free ultrafilter $p$, a $p$-limit is a point whose every neighbourhood contains $C_n$ on a set of indices in $p$. A \emph{selector} on $D\subseteq\omega$ chooses one point of $C_n$ for each $n\in D$ and is identified with its range. Two sets are orthogonal if their intersection is finite. Orthogonality to a family means orthogonality to every member.

\begin{lemma}\label{selector-criterion}
Let $\A$ be an AD family, $C$ a block sequence and $p$ a free ultrafilter on $\omega$. Set $K=\{a\in\A:\tr_C(a)\in p\}$. The sequence $C$ has a Vietoris $p$-limit if and only if every selector on a domain in $p$ meets some member of $K$ infinitely. In that case its $p$-limit is $K$.
\end{lemma}
\begin{proof}
An integer belongs to at most one block, so a $p$-limit can contain only points of $\A$. For each $a\in\A$, the set $\{a\}\cup a$ is clopen in $\Psi(\A)$. Applying the lower Vietoris condition to this set when $a$ belongs to the limit and the upper condition to its complement otherwise shows that any limit equals $K$. A selector orthogonal to $K$ has closure disjoint from $K$. The complement of that closure contains $K$ but omits a point of every block on the selector's domain. If the domain belongs to $p$, this contradicts the upper condition.

Conversely, the condition on selectors implies that $K$ is nonempty. It is closed in $\Psi(\A)$, as is every subset of $\A$. An open set meeting $K$ contains all but finitely many integers of some $a\in K$, so it meets $C_n$ for $p$-many $n$. If $O$ is open, $K\subseteq O$, and $\{n:C_n\not\subseteq O\}\in p$, choose one point of $C_n\setminus O$ for each such $n$. The resulting selector is orthogonal to $K$, a contradiction. These are the lower and upper Vietoris conditions for convergence to $K$.
\end{proof}

Call $a$ positive for $p$ if $\tr_C(a)\in p$. The selector condition persists when one extends the AD family. It also persists when the members are put into disjoint pairs or singletons and each group is replaced by its union. A selector meeting an old positive member infinitely still meets the positive group containing that member infinitely. Any accumulation point of $C$ is a $p$-limit for some free $p$, by extending the family of its neighbourhood hit sets together with the cofinite sets to an ultrafilter.

\subsection{Cardinal characteristics and notation}
The splitting number $\sspl$ is the least size of a family $\mathcal S$ of subsets of $\omega$ such that for every infinite $X\subseteq\omega$ some $S\in\mathcal S$ makes both $X\cap S$ and $X\setminus S$ infinite. The bounding number $\bb$ is the least size of an unbounded family in $\omega^\omega$ under eventual domination $\le^*$. It is regular and uncountable. Indeed, an increasing union of fewer than $\bb$ bounded subfamilies is bounded by an eventual upper bound for their bounds. Also $\cf(\sspl)>\omega$. If a splitting family were the increasing union of countably many families of size less than $\sspl$, one could take successively smaller infinite sets unsplit by the respective families. An infinite pseudointersection would be unsplit by their union.

In the notation of Inamdar \cite{inamdar}, $H_\theta(\rho)$ bounds a meeting number. Explicitly, it asks for $\mathcal H\subseteq[\rho]^{\le\aleph_0}$ of size at most $\rho$ such that
\[
    (\forall X\in[\rho]^\theta)(\exists h\in\mathcal H)\quad |h\cap X|=\aleph_0 .
\]
For $\nh$, the least size of a cover of $\omega^*$ by nowhere dense sets, ZFC gives $\aleph_1<\nh$. Given $\omega_1$ dense open sets, choose successively nonempty basic clopen sets refining them, with infinite integer representatives decreasing modulo finite. At every proper limit stage the preceding countable family has an infinite pseudointersection. A free ultrafilter extending the resulting centered family belongs to all the given open sets. Here $B^*=\{p\in\omega^*:B\in p\}$ denotes the clopen set represented by $B\subseteq\omega$.

In Table~\ref{regions}, $\mathfrak{ap}$ is the least size of an AD family with a subfamily that cannot be weakly separated from its complement. A separator has infinite intersection with every member on one side and finite intersection with every member on the other, with the side required to be met infinitely specified in advance. The notation $\diamondsuit(\bb)$ denotes the parametrized diamond principle for unboundedness \cite{examples}. For the two other hypotheses of \cite{ye}, $\delta=\operatorname{cov}^*(\mathrm{ED}_{\rm fin})$ is the least size of a family of sets of uniformly bounded column width on $\{(n,i):i\le n<\omega\}$ such that every infinite set has infinite intersection with some member. The bound on width may depend on the member. The weak bisecting number $w=\mathfrak s^w_{1/2}$ is the least size of a family of sets $S\subseteq\omega$ such that, for every infinite $X\subseteq\omega$, some $S$ has $1/2$ as a subsequential limit of $|S\cap X\cap n|/|X\cap n|$. Finally, $\operatorname{cov}(\mathfrak D_{\rm fin})$ is the least number of non-finitely dominating families covering $\omega^\omega$. A family is non-finitely dominating if the pointwise maxima of its nonempty finite subsets do not form a dominating family. This covering number is distinct in definition from $\delta$.

\begin{center}
\begin{minipage}{\linewidth}
\refstepcounter{table}\label{notation}
\centering\small
\textbf{Table \thetable. Notation used in the proofs.}\par\smallskip
\setlength{\tabcolsep}{4.5pt}\renewcommand{\arraystretch}{1.12}
\begin{tabular}{|l|p{.63\linewidth}|}
\hline
$C_n,\ W_C$ & a finite block and the union of all blocks in $C$\\ \hline
$\tr_C(a),\ M_C(X)$ & indices of blocks meeting $a$, respectively contained in $X$\\ \hline
$\mathcal H,\ h$ & a family witnessing $H_\theta(\rho)$ and one countable member\\ \hline
$J_C,\ \fin$ & the bounded-width ideal on $W_C$ and the finite-set ideal\\ \hline
$\E,\ \cI(\E)$ & the AD family of pieces and the ideal it generates with finite sets\\ \hline
$L,\ \supp(Z)$ & the sum ideal $\cI(\E)+J$ and the finite support of $Z\in L$\\ \hline
$k(\rho)$ & $\cof([\rho]^\omega,\subseteq)$, the least size of an inclusion-cofinal family\\ \hline
$G_\kappa(\nu)$ & guessing cofinal sets of order type $\kappa$ with countable sets indexed below their supremum\\ \hline
$D_C,\ K_C$ & the chosen block indices and the family of candidate limit points\\ \hline
$\Gamma_{\alpha,t}$ & block indices where selector $\alpha$ takes the opposite side at level $t$\\ \hline
$\mathcal M_0,\ \mathrm{Selectors}$ & auxiliary MAD family and maximal family of selectors in Section~\ref{regular}\\ \hline
$\iota,\ \pi,\ \sigma,\ \sigma_n$ & block index sets in Section~\ref{regular}, with $\sigma\subseteq\pi$ and $\sigma_{n+1}\subseteq\sigma_n$\\ \hline
$\mathrm{Hit}_{\iota},\ \mathrm{Hit}_n$ & families meeting selectors on their indicated domains\\ \hline
$\mathrm{Partners}_n,\ \mathrm{Used}$ & positive partners and previously paired members of $\mathcal M_0$\\
\hline
\end{tabular}
\end{minipage}
\end{center}

\section{When the meeting hypotheses hold}\label{arithmetic}
Theorem~\ref{thmB} allows $\theta=\aleph_0$. In this case a family of countable sets cofinal under inclusion suffices. Theorem~\ref{thmA} always allows $\theta=\aleph_1$ in its Nov\'ak-number bound. In this case the sets to be met are uncountable, and a single countably infinite intersection suffices.

\begin{proposition}\label{automatic}
\leavevmode
\begin{enumerate}[label=(\roman*)]
\item $H_\omega(\rho)$ holds at every infinite $\rho<\aleph_\omega$. In fact $\operatorname{cof}([\aleph_n]^\omega,\subseteq)=\aleph_n$ for $1\le n<\omega$.
\item $H_{\omega_1}(\rho)$ holds for $\aleph_1\le\rho<\aleph_{\omega_1}$.
\item If $H_{\omega_1}(\aleph_{\omega_1})$ holds, then $H_{\omega_1}(\rho)$ holds for all $\aleph_1\le\rho<\aleph_{\omega_1\cdot2}$.
\end{enumerate}
\end{proposition}
\begin{proof}
For (i), we construct at most $\rho$ countable subsets cofinal under inclusion. At $\omega$ one set suffices, namely $\omega$. At each uncountable successor, every countable subset is bounded. Transfer the preceding families to each infinite proper initial segment along a bijection with its cardinality, then take their union. This uses at most $\rho$ sets. At $\rho=\aleph_n$ with $1\le n<\omega$ the reverse bound follows because the cofinal family must cover $\rho$ by countable sets. A cofinal family meets every countably infinite set infinitely.

For (ii), take the countable initial segments of $\omega_1$ at the first step. Any uncountable subset has infinitely many points in one of them. At a successor above $\aleph_1$, every $\aleph_1$-element subset is bounded and the same transfer works. At a limit cardinal below $\aleph_{\omega_1}$ the cofinality is countable, so an uncountable subset has uncountable intersection with a proper initial segment. The families on those initial segments suffice.

For (iii), use the additional hypothesis at $\aleph_{\omega_1}$. Up to $\aleph_{\omega_1\cdot2}$, every subsequent step is a successor or a limit of countable cofinality, so the induction in (ii) continues.
\end{proof}

The induction changes at $\aleph_{\omega_1}$ itself. A cofinal increasing sequence of type $\omega_1$ there can have only countably many points in each proper initial segment. The following sufficient condition treats precisely those cofinal sets.

\begin{proposition}\label{cofinal-source}
Suppose at most $\aleph_{\omega_1}$ cofinal subsets of $\aleph_{\omega_1}$ of increasing order type $\omega_1$ form a maximal family with pairwise finite intersections among such sets. Then $H_{\omega_1}(\aleph_{\omega_1})$ holds.
\end{proposition}
\begin{proof}
Take the countable initial segments of the members of this family. Every unbounded $\aleph_1$-element set contains a cofinal subset of order type $\omega_1$. By maximality, that subset meets a member infinitely, and some countable initial segment of the member already contains infinitely many points of the intersection. For bounded $\aleph_1$-element sets add the families from part (ii) of Proposition~\ref{automatic} on all smaller initial segments. The total number of sets is at most $\aleph_{\omega_1}$.
\end{proof}

\section{Combinatorial lemmas on finite blocks}\label{blocklemmas}

Given a block sequence $C$, write $W_C=\bigcup_n C_n$. On $W_C$, let $J_C$ consist of the sets $Z$ with $\sup_n|Z\cap C_n|<\omega$. In any application $J$ denotes either $J_C$ on $W_C$ or $\fin$ on $\omega$, the ideal of finite sets. Call a set $J$-positive if it is outside $J$. Write $\cI(\E)$ for the ideal generated by finite sets and finite unions from an AD family $\E$, restricted to the domain under discussion, and put $L=\cI(\E)+J$. Thus $Z\in L$ exactly when $Z\setminus\bigcup\mathcal F\in J$ for some finite $\mathcal F\subseteq\E$. A set outside $L$ is $L$-positive. For $Z\in L$ its support
\[
 \supp(Z)=\{e\in\E:Z\cap e\notin J\}
\]
is finite and $Z\setminus\bigcup \supp(Z)\in J$. Indeed, any finite cover modulo $J$ contains $\supp(Z)$ by almost disjointness, and the other terms of this cover meet $Z$ in members of $J$. All almost inclusions and all orthogonality assertions below refer to actual finite errors.

\subsection{Orthogonal subsets of decreasing positive sets}
\begin{lemma}\label{small}
Suppose $|\E|<\bb$ and $Y_n$ is a decreasing sequence of $L$-positive sets. There is a $J$-positive $Q$ orthogonal to $\E$ with $Q\subseteq^*Y_n$ for all $n$.
\end{lemma}
\begin{proof}
We give a direct proof of the selection argument of \cite[Lemmas~2.1--2.2]{ye}. Write $R\perp\E$ if $R\cap e$ is finite for all $e\in\E$.

\emph{Selecting points.} If $V\notin\cI(\E)$, it has an infinite subset orthogonal to $\E$. When only finitely many members meet $V$ infinitely, delete their union. Otherwise choose distinct $e_i\in\E$ with $V\cap e_i$ infinite. For $e\in\E$ let $f_e(i)=1+\max(\{0\}\cup(e\cap e_i))$ when $e\ne e_i$, and set $f_e(i)=0$ otherwise. Since $|\E|<\bb$, fix $g\in\omega^\omega$ with $f_e\le^*g$ for every $e$. Choose distinct $x_i\in V\cap e_i$ with $x_i>g(i)$. For a fixed $e$, all but finitely many of these choices avoid $e$, including all sufficiently late $i$ for which $e_i\ne e$.

\emph{Selecting finite subsets of single blocks.} Let $h\ge1$ and let $\mathcal D$ be a family of $h$-element sets, each contained in one block. Suppose that for every finite $\mathcal F\subseteq\E$ and every finite $u\subseteq\omega$, some $d\in\mathcal D$ is disjoint from $u\cup\bigcup\mathcal F$. We claim that there are infinitely many $d\in\mathcal D$ in distinct blocks whose union is orthogonal to $\E$. For $h=1$, the hypothesis makes the union of the singletons $\cI(\E)$-positive. Apply the preceding paragraph and retain points in distinct blocks, using that the blocks are finite.

Suppose the claim holds for $h$ and that the candidates have $h+1$ points. After disallowing all candidates that meet any prescribed finite subfamily of $\E$, the remaining candidates still have the stated avoidance property. Project each remaining candidate to its least $h$ elements. The projections have the same property. By induction choose infinitely many projections in distinct blocks with orthogonal union, and lift each to one of its original candidates. If the extra points form a set orthogonal to $\E$, these lifts suffice. Otherwise some $e_0\in\E$ contains infinitely many extra points. Retain those lifts as the first sequence, and repeat the argument after disallowing candidates meeting $e_0$. At step $i$ disallow all previously chosen $e_j$, $j<i$.

If this process never finishes at a finite step, it gives distinct $e_i$ and sequences $(d_{i,k})_{k<\omega}$ of lifts, each sequence in distinct blocks, with its extra points in $e_i$. Fix $e\in\E$. For $e\ne e_i$ only finitely many $d_{i,k}$ meet $e$, since the projections have orthogonal union, the extra points are distinct, and $e\cap e_i$ is finite. Let $f_e(i)$ exceed the last such $k$, using zero if none exists or if $e=e_i$. Take one eventual upper bound $g$ of the $f_e$. For each $i$ choose $k_i>g(i)$ with the block of $d_{i,k_i}$ different from all earlier chosen blocks. For fixed $e$, only finitely many $i$ can contribute a point in $e$. This proves the claim for $h+1$.

\emph{The decreasing sequence.} In the block case apply the claim to the $h$-element subsets of single blocks lying in $Y_h$, for each $h\ge1$. The avoidance hypothesis holds since removing a finite union from $\E$ and a finite set from $Y_h$ leaves unbounded block width. Let $Z_h$ be the orthogonal union of the selected packets. In the ordinary case use the first paragraph to take an infinite $Z_h\subseteq Y_h$ orthogonal to $\E$.

For each $e\in\E$ the intersections $e\cap Z_h$ are finite. Take $g$ eventually bounding all functions $h\mapsto 1+\max(\{0\}\cup(e\cap Z_h))$ and put
\[
      R=\bigcup_{h\ge1}\bigl(Z_h\setminus[0,g(h))\bigr).
\]
Then $Z_h\subseteq^*R$ for every $h$, and $R\perp\E$. Indeed, for fixed $e$, all sufficiently late summands miss $e$ and each earlier summand meets $e$ finitely. In the block case choose in $R\cap Z_h$ one of the retained $h$-element packets in a block not used at a previous step. Only finitely many packets in this sequence are excluded by $Z_h\setminus R$ or by previously used blocks. In the ordinary case choose a new point in $R\cap Z_h$. The union $Q$ of the choices is $J$-positive and orthogonal to $\E$. For fixed $n$ the choices with $h\ge n$ belong to $Y_n$, and all earlier choices together are finite.
\end{proof}

\subsection{Avoiding sets of bounded block width}
\begin{lemma}\label{thin}
If $Q$ is $J_C$-positive and $\mathcal W$ is a family of fewer than $\sspl$ sets with $Q\cap W\in J_C$ for each $W\in\mathcal W$, there is a $J_C$-positive $r\subseteq Q$ meeting every $W$ finitely.
\end{lemma}
\begin{proof}
For $n\ge1$ choose a fresh block containing $n^2$ points of $Q$. In it choose disjoint packets $D_{n,i}$ of size $n$ for $i<n$. For each $W$ form a graph on $\omega$ by joining $i<n$ to $n$ if $D_{n,i}$ meets $W$. The number of earlier neighbours of $n$ is at most $\sup_j|Q\cap W\cap C_j|=m_W$. Greedy colouring in natural order properly colours this graph with $m_W+1$ colours. The colour classes of all these graphs together form a family of size less than $\sspl$. Choose an infinite $X=\{x_0<x_1<\cdots\}$ unsplit by every class. For each $W$ all sufficiently late members of $X$ have the same colour for its graph. Thus only finitely many pairs $(x_{2k},x_{2k+1})$ are edges for $W$. The union of the packets $D_{x_{2k+1},x_{2k}}$ meets $W$ finitely and has unbounded block width.
\end{proof}

\subsection{A family that splits all positive sets}
\begin{lemma}\label{positivecuts}
There is a family of at most $\max(\bb,\sspl)$ subsets of $\omega$ such that, for every AD family $\E$, either choice of $J$, and every $L$-positive $Y$, some member cuts $Y$ into two $L$-positive pieces.
\end{lemma}
\begin{proof}
First choose successive finite sets $D_j\subseteq Y$ such that the union of any infinitely many is $L$-positive. If just finitely many $e\in\E$ meet $Y$ in a $J$-positive set, delete their union. From the remainder take one point at a time for $\fin$, or $j+1$ points in a fresh single block for $J_C$. In this case every other old member has $J$-small intersection with the remainder, so the union of infinitely many choices is $L$-positive. If infinitely many $e$ have $J$-positive intersection with $Y$, choose distinct such $e_i$. At step $j$ take from each $Y\cap e_i$ with $i\le j$ a single point, or a packet of $j+1$ points in one block. The resulting union over infinitely many steps meets each $e_i$ in a $J$-positive set, so is $L$-positive. In all cases each finite step can be carried out beyond the preceding maximum.

Use an unbounded family of $\bb$ strictly increasing functions $q:\omega\to\omega$ and a splitting family of size $\sspl$. Some $q$ has infinitely many intervals $[q(n),q(n+1))$ each containing a whole $D_j$. Indeed, choose increasing $f$ with each $[t,f(t))$ containing a whole packet. If eventually $q(n+1)<f(q(n))$ for every $q$, the function $n\mapsto f^n(n)$ eventually dominates them all. Split the infinite set of good interval indices. Taking unions of intervals on the chosen side for all pairs of a $q$ and a splitting set gives the asserted family. This interval method is also used in \cite{mrs}.
\end{proof}

\subsection{Splitting on disjoint sets}
\begin{lemma}\label{shell}
Fix pairwise disjoint sets $D_i\subseteq\omega$. There are $\bb$ cuts such that, whenever infinitely many distinct $i$ have distinct $e_i\in\E$ with $Y\cap e_i\cap D_i$ $J$-positive, one cut splits $Y$ into two $L$-positive sets.
\end{lemma}
\begin{proof}
Choose a $\le^*$-increasing unbounded family $(f_\xi)_{\xi<\bb}$ of strictly increasing functions on $\omega$, by bounding all earlier functions at each stage and incorporating a member of a fixed unbounded family. Use the cuts
\[
 B_\xi=\bigcup_i(D_i\cap[0,f_\xi(i)]) .
\]
On $Y$, the complementary side retains a $J$-positive part of every listed $e_i$, hence is $L$-positive. Suppose all $Y\cap B_\xi$ belong to $L$. Their finite supports increase with $\xi$, since the cuts increase modulo finite. Their union $F$ is finite by $\cf(\bb)>\omega$. Outside $\bigcup F$, each $Y\cap B_\xi$ belongs to $J$. For infinitely many relevant $i$ we have $e_i\notin F$. In $Y\cap e_i\cap D_i\setminus\bigcup F$ choose one point, or $i+1$ points in one fresh block for $J_C$, and let $g(i)$ bound the choices. Some $f_\xi(i)>g(i)$ for infinitely many such $i$. Indeed, otherwise composing $g$ with the next index in this infinite domain bounds the whole family by monotonicity. The corresponding cut has $J$-positive remainder off $\bigcup F$, a contradiction.
\end{proof}

\section{Reduction to two properties of a splitting tree}\label{construction}
\subsection{Labels, states and searches}
Fix $\mu=\sspl$. The tree is $2^{<\mu}$. A \emph{cut} at a node $v$ is a subset $d_v$ of $\omega$, with sides $d_v^1=d_v$ and $d_v^0=\omega\setminus d_v$. An infinite set $e$ has \emph{label} $v$ if $e\subseteq^*d_{v\restriction t}^{\,v(t)}$ for every $t<\operatorname{dom}v$. Thus sets with incompatible labels have finite intersection. The \emph{opposite side} at $t$ is $d_{v\restriction t}^{\,1-v(t)}$.

Every limit level and every level with even finite remainder is adjustable. At the other levels a fixed rule gives $d_v$ from $v$ and the cuts at its strict prefixes. An unrecorded adjustable node has default cut $\varnothing$. These conventions determine every cut by recursion on the level. Once a value is recorded it is fixed.

\emph{States.} A state consists of an AD family $\E$ of fewer than $\cc$ pieces, a downward-closed tree $T\subseteq 2^{<\mu}$ covered by fewer than $\cc$ chains, and fixed cuts at its nodes consistent with the rule. Each $e\in\E$ has a terminal label $w_e^\frown1$ whose strict prefixes belong to $T$. The node $w_e$ is adjustable, $d_{w_e}=e$, and $e$ has that label in the sense defined above. The terminal labels of distinct pieces are incompatible. The state can also record other nodes. Recording a new label fixes all its strict prefixes. Since $T$ is downward closed, choosing a cut at a fresh adjustable node preserves every previously recorded cut.

\emph{Searches.} Fix a state. The underlying set $W$ is either $\omega$, with $J=\fin$, or $W_C$, with $J=J_C$, for any block sequence $C$. Write $L=(\cI(\E)\restriction W)+J$ and take all search domains $X,Y$ to be subsets of $W$. For a bit sequence $v$ and $t<\operatorname{dom}v$ write $U_t(v)=d_{v\restriction t}^{\,v(t)}$ and $W_t(v)=\omega\setminus U_t(v)$. A search from $X\notin L$ with $\omega$ splits consists of $v\in2^{<\mu}$ and a strictly increasing sequence $(t_j)_{j<\omega}$ cofinal in $\operatorname{dom}v$, with the following properties. For each $t<\operatorname{dom}v$ put
\[
   Y_t=X\cap\bigcap_{\,j:\,t_j<t}U_{t_j}(v).
\]
The intersection uses only finitely many previously selected sides. At $t=t_j$ both $Y_t\cap U_t(v)$ and $Y_t\cap W_t(v)$ lie outside $L$. At every other $t$, the former lies outside $L$ and the latter belongs to $L$. Thus the domain changes exactly at the listed splits.

\begin{theorem}[Reduction]\label{reduction}
Suppose a rule for the specified cuts satisfies both properties below for every state and both choices of $J$.
\begin{enumerate}[label=(\arabic*)]
\item\label{fork} For every $Y\notin L$ and $v\in2^\mu$, some $t<\mu$ satisfies $Y\cap W_t(v)\notin L$.
\item\label{extract} For every search from $X\notin L$ with $\omega$ splits and $v\notin T$, there exists $r\subseteq X$ with $r\notin J$, $r\perp\E$, and $r\subseteq^* U_t(v)$ for all $t<\operatorname{dom}v$.
\end{enumerate}
Then $\pc$ holds.
\end{theorem}

\subsection{Obtaining a new labelled set}
Start from $X\notin L$ and follow the unique positive side while it exists. If this continued to height $\mu$, every opposite side would have $L$-small intersection with $X$, contrary to property~\ref{fork}. At a split intersect the current set with either positive side. Previously discarded sides have $L$-small intersection with this smaller set. Property~\ref{fork} therefore forces another split beyond the prefix already chosen. After $\omega$ splits the choices give $\cc$ pairwise incompatible labels, all of length below $\mu$ because $\cf(\mu)>\omega$. Each chain meets this antichain at most once. The chain bound in the definition of a state gives a label $v\notin T$, so property~\ref{extract} supplies the new piece.

Whenever a piece $r$ is made actual at a fresh limit label $v$, give $v$ the adjustable cut $r$, and give the piece terminal label $v^\frown1$. The original ancestors keep their values. A later search cannot follow the whole terminal label of an old piece $e$, since at its last cut the selected side would be $e\in \cI(\E)$, while every selected side was positive on the current search set. Nor can a new label outside $T$ be an initial segment of an old terminal label. Consequently the new label and each old terminal label have a first disagreement.

\subsection{Selectors on one common subsequence}\label{selector-supply}
Suppose the search gives a $J_C$-positive $r\subseteq W_C$ with fresh limit label $v$. Commit its strict prefixes. Starting at $v$, choose successively narrower infinite sets of block indices on which the widths tend to infinity. At each adjustable stage split every current piece in each block into two parts of sizes differing by at most one, using that node's cut. At each intervening specified level, keep for each current piece its larger side in each block and thin the common domain to make the finitely many chosen bits constant. The widths of all the finitely many survivors still tend to infinity. The descendants are new nodes, so the adjustable cuts are available. Taking countably many rounds and one fresh index $n_k$ after round $k$, choose one point for each piece at that round in $C_{n_k}$. Each binary branch yields an infinite selector (one point in every $C_{n_k}$), all on $D_C=\{n_k:k<\omega\}$. Branches that separate eventually have disjoint choices. Their labels all have the same limit length and are pairwise incompatible. Choices at finitely many early rounds do not affect a label. Commit the nodes and cuts strictly below the branch endpoints, leaving the endpoints available.

Each earlier supply loses at most one branch when one new limit label outside $T$ is used. Indeed, every strict prefix of its endpoint was already recorded, and its different endpoints are incompatible. Discard the possible comparable branch. A new supply is built above its fresh stem, so all its survivors are incompatible with every surviving branch of every earlier supply. When promoting a surviving selector, discard it from its own supply and record its endpoint and private cut as for any actual piece. Thus each supply still has $\cc$ available selectors at every proper stage. This uses only the number of recorded stems and promotions at that stage.

These operations preserve the chain bound for $T$. One piece records a single chain of prefixes. A new supply records the prefixes of its stem and only countably many nodes above it, since each of its finite rounds has finitely many nodes. Thus at stage $\alpha<\cc$ the recorded nodes can be covered by at most $\max(\aleph_0,|\alpha|)$ chains. This bound also holds when $\cc$ is singular.

\subsection{The recursion over all block sequences}
Partition $\omega$ into countably many infinite sets. In each part in turn, use an ordinary search to obtain a single member contained in that part. These searches start with positive sets by disjointness. Enumerate all pairs $(C,X)$, $X\subseteq\omega$, and all infinite $Z\subseteq\omega$ as tasks, repeating each cofinally often in $\cc$ steps. An infinite AD family never covers $\omega$ by a finite subunion modulo finite.

Alongside the tree state keep the members of $\A$, the admitted members $K_C$ and the available selectors for each processed $C$ with a supply on $D_C$. Each member of $\A$ consists of one or two pieces, and each piece is used in only one member. After completing each member we have $\cI(\E)=\cI(\A)$.

When $C$ is first processed, if $W_C\in \cI(\E)+J_C$, fix a finite list of actual members witnessing a uniform bound on the residual block sizes. Pass to an infinite subsequence on which the old hit pattern and the residual size are constant. Enumerate the residual points of each block in order. For each of the finitely many positions, if an old member meets its range infinitely, thin to those hits. Otherwise the range is orthogonal to the old family and is $\cI(\E)$-positive. Use the ordinary search to add an infinite subset as a member, and thin to its hits. On the final subsequence each block lies in the union of a fixed finite nonempty list $K$ of members and hits every member of $K$. The blocks therefore converge in the full Vietoris topology to $K$, since a prescribed neighbourhood omits only finitely many points of each chosen member and the blocks are disjoint. This persists through all extensions.

In the other case create the supply for $C$ just described. Maintain a set $K_C$ of actual members such that $D_C$ and all their traces have the strong finite intersection property. Promote one selector as a member to make $K_C$ nonempty. Test all existing members, then each later member at its creation, adjoining it if the intersection property persists. Every omitted $e$ has a permanent finite witness $G_e\subseteq K_C$ such that
\[
 D_C\cap\tr_C(e)\cap\bigcap_{a\in G_e}\tr_C(a)\text{ is finite}.
\]
Every new member with trace containing $D_C$ is admitted. These tests are made separately for every active $C$.

For its task $(C,X)$ put $Y=\bigcup_{n\in D_C}(C_n\setminus X)$. If $Y\notin \cI(\A)$, use the ordinary search to obtain an infinite piece $b\subseteq Y$ orthogonal to the old pieces. Commit $b$ and discard any affected branches. From the still available supply for $C$ take a selector $r$, and promote it. Add $a=b\cup r$ as \emph{one} actual member. Its trace contains $D_C$, and $a\setminus X$ is infinite. No ideal membership test is made between the two promotions. The maximality task for $Z$ adds an infinite subset by ordinary search if the family does not yet meet $Z$ infinitely. One additional ordinary search in $\omega$ per stage supplies a new member and gives size $\cc$. Take unions at limits. Almost disjointness of pieces with incompatible labels and the maximality tasks give a MAD family.

\subsection{Verification of the accumulation points}
Fix a $C$ for which a supply was created and let $K$ be its final $K_C$, a nonempty closed subset of the discrete closed subspace $\A$. Suppose $a\subseteq^*X$ for every $a\in K$. The task $(C,X)$ could not have performed its repair, which would have put an $a$ with $|a\setminus X|=\aleph_0$ in $K$. Thus at that stage $Y$ was covered by a finite list $\mathcal F$ of actual members and a finite error. For a finite $G\subseteq K$, intersect $D_C$ and the traces of $G$ and of all the $G_e$ for $e\in \mathcal F\setminus K$. Infinitely many indices remain. Discarding finitely many of them avoids $\mathcal F\setminus K$, the finite error and the points of $\bigcup_{a\in \mathcal F\cap K}(a\setminus X)$. All the remaining $C_n$ lie entirely in $X$ and hit every member of $G$.

We have shown that for every finite $G\subseteq K$ and every $X$ almost containing all members of $K$, infinitely many blocks lie in $X$ and meet every member of $G$. This is exactly the finite-intersection criterion of Lemma~\ref{finite-certificate}. Thus $K$ is an accumulation point. The block-sequence criterion gives pseudocompactness for this single final family, completing the proof of Theorem~\ref{reduction}.\qed

\subsection{Complete separability for the same family}\label{simultaneous}

The proof permits extra requirements on the actual members. It is important here that a piece need never be enlarged once it has been declared a member.

\begin{proposition}\label{amalgamation}
Under the hypotheses of Theorem~\ref{reduction}, the witness $\A$ to $\pc$ can be chosen as follows. For any nonempty finite list $(W_i,J_i,X_i)_{i<m}$, let each $(W_i,J_i)$ be either $(\omega,\fin)$ or $(W_{C^i},J_{C^i})$ for an arbitrary block sequence $C^i$, and $X_i\subseteq W_i$. If
\[
          X_i\notin\cI(\A)+J_i\qquad(i<m),
\]
there are $\cc$ distinct $a\in\A$ such that
\[
             a\subseteq\bigcup_{i<m}X_i,\qquad
             a\cap X_i\notin J_i\quad(i<m).
\]
\end{proposition}
\begin{proof}
Interleave every finite list $\cc$ times, using a bijection between $\cc$ and $\cc\times\cc$. At a visit require each $X_i$ to be positive for the current family of pieces $\E_0$ and its own ideal. Otherwise do nothing.

Start with $u=\varnothing$. At entry $i$ do nothing if $u\cap X_i\notin J_i$. In the remaining case $X_i$ is still positive relative to the current pieces. Indeed, a cover modulo $J_i$ by finitely many old and newly recorded pieces would cover $X_i$ by finitely many old pieces modulo $J_i$, as all new pieces are contained in $u$. Obtain a fresh labelled $J_i$-positive piece inside $X_i$ by Section~\ref{construction}, record its private cut, discard any affected branch of each supply and adjoin the piece to $u$.

After the last step declare $u$ to be a single new member and apply every active trace test to it. Between visits $\cI(\E)=\cI(\A)$ still holds, since each completed member is a finite union of pieces and each piece belongs to its member. No trace test was performed on a partial union. Each visit adds finitely many chains and removes at most finitely many branches from each supply, so all bounds used in the proof of Theorem~\ref{reduction} persist. A list positive in the final family was positive at every visit. The members obtained at its visits are distinct by almost disjointness.
\end{proof}

The case $m=1$ gives complete separability for $\fin$. It also gives a member literally contained in $X\subseteq W_C$ with unbounded $C$-width whenever $X\notin\cI(\A)+J_C$. In particular, for every sequence with $\sup_n|C_n|=\omega$, some $a\in\A$ has $\sup_n|a\cap C_n|=\omega$. Indeed, if $W_C$ lies in the sum ideal, one member in a finite cover modulo $J_C$ must already have this property.

\begin{corollary}\label{ED-fin}
For this same $\A$, if $X\subseteq\omega$ and $X\notin\cI(\A)$, then
\[
             \cI(\A)\restriction X\not\le_K\ed .
\]
\end{corollary}
\begin{proof}
On $\Delta=\{(n,i):i\le n<\omega\}$ put $\Delta_n=\{(n,i):i\le n\}$. The ideal $\ed$ consists of sets having uniformly bounded intersections with these columns. A Kat\v etov reduction as in the display with $\le_K$ would be a map $f:\Delta\to X$ sending every set in $\cI(\A)\restriction X$ by inverse image into $\ed$, in the terminology of \cite{bghr}.

Each value then has bounded multiplicity within columns. If the bounds have no common finite bound, choose distinct values $y_j$ with multiplicities at least $j+1$ in distinct columns. At any step finitely many previous values and columns have bounded multiplicities. Some member of $\A$ contains infinitely many $y_j$ by maximality, contradicting the reduction. If all multiplicities are bounded by $r$, recursively choose columns whose images contain disjoint finite sets $C_j$ of size $j+1$. This is possible since $|f[\Delta_n]|\ge(n+1)/r$ and only finitely many points have been used. Unbounded width for some $a$ in these $C_j$ implies unbounded column width for $f^{-1}[a\cap X]$, again a contradiction.
\end{proof}
In fact this last argument works on every infinite $X$. Positivity is used to ensure the restriction is a proper ideal.

\section{The case \texorpdfstring{$\sspl\le\bb$}{s at most b}}\label{rowcase}
\subsection{The meeting family and the splitting tests}
Consider first Theorem~\ref{thmA}\ref{thmA-strict}, and put $\mu=\sspl<\bb$. Fix a splitting family $(S_\xi)_{\xi<\mu}$, and at distinct specified levels $t(\xi)$ use the cuts $S_\xi$. Fix a family $\mathcal H$ witnessing $H_\theta(\mu)$ and enumerate each infinite $h\in\mathcal H$ without repetition as $(h_i)_{i<\omega}$. For each pair $(h,\xi)$ assign another specified level above all $t(h_i)$. This is possible because there are at most $\mu$ pairs, their countable sets of levels are bounded in $\mu$, and each tail has $\mu$ available levels.

At a node on the assigned level let $U_i$ be the side chosen by its prefix at $t(h_i)$. Use the cut
\[
 B_{h,\xi}=\bigl\{x\in\omega:\min\{i:x\notin U_i\}
              \text{ exists and belongs to } S_\xi\bigr\}.
\]
Membership with a prescribed first index $i$ depends only on the first $i+1$ choices.

\begin{lemma}\label{badblock}
Fix a branch of length $\mu$ and write $W_t$ for its opposite side at level $t$. There are no disjoint finite sets $P_n$ with $|P_n|\to\infty$ and $\sup_n|P_n\cap W_t|<\omega$ at every level $t$.
\end{lemma}
\begin{proof}
Suppose the bound at $t$ is $m_t$. Choose $\theta$ selectors $d_\alpha(n)\in P_n$ that are pairwise eventually different. To do so, take distinct binary reals and inject the strings of length $\lfloor\log_2|P_n|\rfloor$ into $P_n$ at each $n$, after deleting the finite set of empty blocks. Put
\[
       \Gamma_{\alpha,t}=\{n:d_\alpha(n)\in W_t\}.
\]
For every $\alpha$, the open set $\bigcup_{\xi<\mu} \Gamma_{\alpha,t(\xi)}^*$ is dense in $\omega^*$. Indeed, on any infinite set of indices the selector has infinite range. Some $S_\xi$ splits this range, so infinitely many indices belong to its opposite side. As $\theta<\nh$, there is a free ultrafilter $p$ in all these open sets. At any one level $t$ at most $m_t$ rows $\alpha$ have $\Gamma_{\alpha,t}\in p$. Otherwise we could intersect $m_t+1$ such members of $p$ with a cofinite set on which the corresponding selections are distinct. A block would then contain $m_t+1$ points of $W_t$.

For each row choose $\xi$ with $\Gamma_{\alpha,t(\xi)}\in p$. There are $\theta$ distinct chosen coordinates, by the finite bound at each level. Keep one row for each of these coordinates. Some $h\in\mathcal H$ meets their set infinitely. Enumerate the distinct retained rows corresponding to this intersection by $(\alpha_j)_{j<\omega}$. For each $j$ the index
\[
       k_j=\min\{i:\Gamma_{\alpha_j,t(h_i)}\in p\}
\]
exists, and $k_j\to\infty$ since every fixed level accounts for only finitely many rows. Choose $S_\xi$ splitting the infinite set $\{k_j:j<\omega\}$. For each $j$, on a set in $p$ the first $i$ with $d_{\alpha_j}(n)\notin U_i$ is exactly $k_j$, since only the finitely many indices $i\le k_j$ have to be decided. Consequently membership in $B_{h,\xi}$ holds on a set in $p$ for infinitely many retained rows and membership in its complement does so for infinitely many others. Whichever side the branch selects at this level, the finite bound on the number of opposite rows fails.
\end{proof}

\subsection{Verification of the two assertions}
If $\mu<\bb$ and a positive set $Y$ followed unique positive sides throughout a branch, collect the finite supports of $Y\cap W_t$ along the whole branch. Their union $\mathcal E_0$ has size at most $\mu<\bb$. Lemma~\ref{small}, with constant input $Y$ and old subfamily $\mathcal E_0$, gives a $J$-positive set orthogonal to $\mathcal E_0$ and almost contained in $Y$. Intersecting it with $Y$ gives $Q\subseteq Y$. It has $J$-small intersection with every opposite side. For $J=\fin$ this contradicts splitting by the family $(S_\xi)_{\xi<\mu}$. For $J=J_C$, take $P_n\subseteq Q$ in distinct original blocks with sizes tending to infinity and use Lemma~\ref{badblock}. This proves assertion~\ref{fork} of Section~\ref{construction}, including previously read prefixes. If $\mu=\bb$, the family in Lemma~\ref{positivecuts} has size $\mu$. Assign its members to specified levels. For a fixed positive $Y$ one of these cuts has two positive sides. It must occur beyond any prefix on which $Y$ has small intersection with every opposite side. This proves assertion~\ref{fork} at equality without using $H_\theta(\mu)$.

For a limit label $v$ obtained by countably many actual binary splits, write $Y_j$ for the positive set on its $j$th intervening segment. Collect the finite supports of the intersections with the opposite sides on those segments into $\mathcal E_0$. At an actual binary split $Y_{j+1}$ is already contained in the selected side. There are at most $\max(\aleph_0,|\operatorname{dom}v|)<\mu\le\bb$ relevant supports. Lemma~\ref{small} yields a $J$-positive $Q$ orthogonal to $\mathcal E_0$ and almost contained in every $Y_j$. Its intersection with each opposite side belongs to $J$. In the block case apply Lemma~\ref{thin} to the fewer than $\sspl$ opposite sides. In the ordinary case nothing further is required. The result follows $v$ modulo finite and hence, by the terminal cuts, is orthogonal to all old pieces. Delete any finite error outside the initial $X$. This proves assertion~\ref{extract}. Theorem~\ref{reduction} now gives Theorem~\ref{thmA}. At $\sspl=\bb$ the extraction and the preceding use of Lemma~\ref{positivecuts} give Theorem~\ref{thmA}\ref{thmA-equal} at every cardinal height.

\section{The case \texorpdfstring{$\bb<\sspl$}{b below s}}\label{longcase}
Put $\kappa=\bb$ and $\mu=\sspl$. Use specified levels for the positive splitters of Lemma~\ref{positivecuts}, which give assertion~\ref{fork}. Since a proper prefix can have at least $\bb$ levels, its supports cannot simply be combined and passed to Lemma~\ref{small}.

\subsection{Which sets of coordinates must be detected?}
A search in Theorem~\ref{reduction}\ref{extract} uses only a label of length strictly below $\mu$. Thus every set of coordinates tested in that search has supremum strictly below $\mu$, even if $\mu$ is singular. A full branch occurs in property~\ref{fork}, already supplied by Lemma~\ref{positivecuts}.

\begin{definition}\label{schedule}
Let $\omega<\kappa<\mu$ with $\kappa$ regular. A schedule on $\mu$ assigns tests at distinct levels $t<\mu$ with odd finite remainder, leaving a separate infinite set of odd remainders available for positive splitters. A table $h$ is a countably infinite set of ordinals. For every $X\subseteq\mu$ of increasing order type $\kappa$ with $\gamma=\sup X<\mu$, some table $h$ meets $X$ infinitely and has the following property. For each infinite initial segment $h'$ of $h$ in the ordinal order, including $h$, and each $\xi<\kappa$, a test reading $h'$ with index $\xi$ is assigned at a level in
\[
                         (\sup h,\gamma).
\]
A test is specified by $(h',\xi)$. The same test may be assigned at several levels.
\end{definition}

We give the interpretation of a test when $\kappa=\bb$. The next section will characterize the existence of the schedule without using MAD families.

\begin{proposition}\label{scheduled-pmad}
If $\kappa=\bb<\mu=\sspl$ and a schedule on $\mu$ exists, Theorem~\ref{reduction} applies.
\end{proposition}
\begin{proof}\label{long-extraction}
To interpret the tests, enumerate a table segment $h'$ as $(v_i)_{i<\omega}$ and let $U_t$ be the side chosen at coordinate $t$. For each $\xi<\bb$ apply the cut of Lemma~\ref{shell} to
\[
 D_i=\bigcap_{j<i}U_{v_j}\ \setminus\ U_{v_i},
 \qquad \bigcap_{j<0}U_{v_j}=\omega.
\]
These disjoint sets depend only on the current prefix. Fix a segment of a search on which $Y$ is held constant and only unique positive sides are followed. Consider old pieces $e$ such that $Y\cap e$ is $J$-positive and their labels first disagree with the history on this segment.

Fewer than $\kappa$ distinct coordinates can be such disagreements. Otherwise take the first $\kappa$ as $X$ and use the schedule. The supremum of $X$ is at most the length of the search label, which is strictly less than $\mu$. In the supplied table take increasing disagreement coordinates $t_i$ with supremum $\beta$, and use $h'=h\cap\beta$. For any $k$, choose a new $t_i$ beyond the first $k$ terms of the enumeration of $h'$, and write $t_i=v_j$, where $j\ge k$. A piece witnessing this disagreement lies almost entirely in all of $U_{v_0},\ldots,U_{v_{k-1}}$ and almost entirely outside $U_{t_i}$. Its intersection with $Y$ has a $J$-positive part in some $D_l$ with $k\le l\le j$. Repeating beyond the previously chosen index gives infinitely many distinct indices and pieces. Lemma~\ref{shell} gives a split. Its scheduled level is after the start of the constant segment (it exceeds $\sup h$) and before $\sup X$, a contradiction. Each disagreement coordinate accounts for only finitely many of the pieces, since the intersection of the opposite side with $Y$ is in $L$ and has finite support.

Take a limit label $v$ outside $T$ from the search. Collect the pieces just counted on each constant segment into $\mathcal E_0$. There are fewer than $\bb$ in all by regularity. For an opposite side $W_t$ on a constant segment with domain $Y_j$, every $e\in \supp(Y_j\cap W_t)$ belongs to $\mathcal E_0$. Its first disagreement exists by the private terminal cut and occurs by $t$. Otherwise the label would follow the selected side at $t$ or would be a prefix of $v$. A disagreement at an earlier actual binary split is impossible since $Y_j$ is contained in the side chosen there. At a disagreement on an earlier constant segment the old domain contains $Y_j$, so $e$ was already counted.

Lemma~\ref{small} applied to $\mathcal E_0$ produces a $J$-positive $Q$ almost contained in all $Y_j$ and orthogonal to $\mathcal E_0$. Hence its intersections with opposite sides are $J$-small. There are strictly fewer than $\sspl$ such sides, even when $|\operatorname{dom}v|\ge\bb$. Lemma~\ref{thin} in the block case finishes the extraction. Incompatible labels give actual finite intersections with all old pieces. This proves assertion~\ref{extract}. Theorem~\ref{reduction} now yields $\pc$ with Proposition~\ref{amalgamation}.
\end{proof}

\section{A characterization by guessing at regular cardinals}\label{early}

The following implication needs a guessing family at only one successor. Its proof allows a common bound on the number of countable sets at all smaller cardinals.

\begin{lemma}\label{pullback}
If $\omega<\kappa\le\lambda$ and $\kappa$ is regular, then $G_\kappa(\lambda^+)$ implies $H_\kappa(\lambda)$.
\end{lemma}
\begin{proof}
Take witnesses $(D_\xi)_{\xi<\lambda^+},F$ to $G_\kappa(\lambda^+)$. Choose $\delta\in F\cap E^{\lambda^+}_\kappa$ with
\[
                      \alpha<\delta\ \Longrightarrow\ \alpha+\lambda<\delta .
\]
The closure points of this function form a club. For each $\kappa\le\rho\le\lambda$ with $\cf\rho=\kappa$, fix a strictly increasing cofinal map $e_\rho:\rho\to\delta$. To obtain it, partition $\rho$ into $\kappa$ successive bounded intervals and place each interval above the previous images and a prescribed term of a cofinal sequence in $\delta$. The preceding images are bounded at each step by $\cf\delta=\kappa$, and the closure property leaves room for the next interval. Each unbounded $\kappa$-element set in $\rho$ has a cofinal subset of order type $\kappa$. Hence some member of
\[
                \{e_\rho^{-1}[D_\xi]:\xi<\delta\}
\]
meets it infinitely. This family has size at most $\lambda$.

Induct on the cardinals $\rho\in[\kappa,\lambda]$, keeping $\lambda$ as the bound on the size of the family. At $\kappa$ all inputs are unbounded. For larger $\rho$ take the families on all proper initial segments, at cost at most $\rho\cdot\lambda$. This suffices unless the input is unbounded and has no bounded part of size $\kappa$, in which case $\cf\rho=\kappa$ by regularity of $\kappa$. Use the displayed family. At $\rho=\lambda$ the desired bound follows.
\end{proof}

\begin{theorem}\label{exact}
Let $\omega<\kappa<\mu$ be cardinals with $\kappa$ regular. The following are equivalent.
\begin{enumerate}[label=(\roman*)]
\item There is a schedule as in Definition~\ref{schedule} on $\mu$.
\item $G_\kappa(\nu)$ holds at every regular cardinal $\kappa<\nu\le\mu$.
\end{enumerate}
In particular, these statements imply $H_\kappa(\lambda)$ at every cardinal $\kappa\le\lambda<\mu$.
\end{theorem}

\begin{proof}
For (i) implies (ii), let $D_t$ be the table segment read at $t$, or the empty set at a level with no test. We may assume that the entries read are below $t$, since any other test can be deleted. Restrict this sequence to $\nu$. For a set cofinal in $\delta<\nu$ of order type $\kappa$, a test on the whole witnessing table occurs below $\delta$. Thus we can use the entire $\nu$ as our club.

Assume (ii). For each cardinal $\kappa\le\lambda<\mu$ apply Lemma~\ref{pullback} to $G_\kappa(\lambda^+)$ to get $H_\kappa(\lambda)$. We use these families at the smaller heights in the induction.

\medskip\noindent\emph{Placement of tests.}
A countable table has only countably many initial segments. All the required tests for one table thus use at most $\kappa$ positions. On an interval of infinite cardinal order type $\rho\ge\kappa$, any fixed infinite set of odd remainders gives $\rho$ positions in every proper tail. We can therefore put at most $\rho$ tests at distinct such positions by recursion, respecting an individual lower bound strictly below the end of the interval for each test.

When inserting an earlier schedule in an interval, translate its entries and positions by the left endpoint. Use separate infinite sets of odd remainders for the inherited tests and for each new list of instructions. More explicitly, an inherited position $\omega\cdot\xi+n$ can be moved to $\omega\cdot\xi+(8n+1)$, reserving remainders $8n+3$ and $8n+5$ for new tests and $8n+7$ for positive splitters. This replaces the inherited list. If positive splitters have already been assigned, move all inherited nonadjustable instructions together, including those splitters. The moved tests read the original translated ordinal coordinates. Finite delay preserves the upper bound because every relevant supremum has cofinality $\kappa$. Even positions and limit levels remain adjustable.

\medskip\noindent\emph{Induction on the height.}
At each cardinal $\kappa\le\nu\le\mu$ construct a schedule, also allowing $\sup X=\nu$ if $\nu<\mu$. At $\kappa$ all inputs are cofinal and all countable tables are bounded. Use $H_\kappa(\kappa)$ and place the tests above their respective tables.

Let $\nu>\kappa$ be regular. Fix witnesses to $G_\kappa(\nu)$. For each infinite $D_\xi$ place its tests strictly above $\xi$ and $\sup D_\xi$. By regularity shrink the club so that at each of its points $\delta$ all tests for indices $\xi<\delta$ have already occurred below $\delta$. We may shrink it further as follows and include $0$. If $\nu=\lambda^+$, take only ordinal multiples $\lambda\cdot\zeta$. At a regular limit $\nu$ take only infinite cardinals at least $\kappa$ as positive club points. These restrictions are club conditions. The tests so far handle any $\gamma=\sup X$ on the club.

Let $\gamma$ be strictly between consecutive club points. The tail of $X$ in this gap has order type $\kappa$. At a regular limit $\nu$ each gap has the order type of a smaller cardinal, so translate the corresponding schedule into it. At $\nu=\lambda^+$ a gap $I$ has cardinality $\lambda$ but may have larger order type. Divide it into consecutive blocks of order type $\lambda$ and translate the schedule on $\lambda$ inside each. Also transfer $H_\kappa(\lambda)$ to the \emph{whole} gap by a bijection. In each block place the tests for all infinite restrictions of these tables to the part of the gap before the block, strictly above the block's left endpoint. There are at most $\lambda$ such tests per block.

If a block begins below $\gamma$ and ends at or above it, the internal schedule handles a tail of $X$. Otherwise $\gamma$ is a limit of block boundaries. Some table on the whole gap meets the tail infinitely. Countably many such hits are bounded below $\gamma$, so one full block between that bound and $\gamma$ suffices. The restricted table still contains the hits and its tests meet the required bounds.

Finally suppose $\nu>\kappa$ is singular. Put $\tau=\cf\nu$ and choose a continuous strictly increasing cofinal sequence of cardinals $(\lambda_i)_{i<\tau}$ starting at or above $\max(\tau,\kappa)$. Set $\lambda_\tau=\nu$. Translate the earlier schedules into $[0,\lambda_0)$ and $[\lambda_i,\lambda_{i+1})$ for $i<\tau$. The remaining suprema have the form $\lambda_j$ with $j\le\tau$ a limit of cofinality $\kappa$ and $\lambda_j<\mu$. For each such $j$ enumerate a family witnessing $H_\kappa(\lambda_j)$ with indices $\xi<\lambda_j$. For a table $h$ of index $\xi$ choose $i<j$ with
\[
                         \max(\xi,\sup h)<\lambda_i .
\]
This is possible by continuity and uncountable cofinality. Put its tests in $[\lambda_i,\lambda_{i+1})$. At most $\tau\cdot\lambda_i\cdot\kappa=\lambda_i$ tests are assigned to this interval, counting all $j$ simultaneously. This covers all remaining suprema and completes the proof.
\end{proof}

\begin{proof}[Proof of the general assertion of Theorem~\ref{thmD}]
Use Theorem~\ref{exact} with $\kappa=\bb$ and $\mu=\sspl$, followed by Proposition~\ref{scheduled-pmad}.
\end{proof}

\subsection{Sources of the guessing condition}

\begin{lemma}\label{easyguess}
Let $\omega<\kappa<\nu$ be regular.
\begin{enumerate}[label=(\roman*)]
\item Suppose that for each $\beta<\nu$ there are fewer than $\nu$ countable subsets of $\beta$ meeting every $\theta$-element subset of $\beta$ infinitely, for a fixed infinite $\theta<\kappa$. Then $G_\kappa(\nu)$ holds.
\item In particular, the conclusion holds if $k(\rho)=\cof([\rho]^\omega,\subseteq)<\nu$ for every infinite cardinal $\rho<\nu$.
\end{enumerate}
\end{lemma}
\begin{proof}
Enumerate all the families in $\nu$ positions. By regularity there is a club of $\delta$ such that all tables for each $\beta<\delta$ have indices below $\delta$. The first $\theta$ elements of a set of order type $\kappa$ cofinal in such a $\delta$ are bounded in $\delta$. Apply the family for a sufficiently large $\beta<\delta$. For (ii) take $\theta=\aleph_0$ and use inclusion-cofinal families.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thmB}]
For every regular $\bb<\nu\le\sspl$ and $\beta<\nu$ pull a family witnessing $H_\theta(\max(\bb,|\beta|))$ back by an injection from $\beta$. Lemma~\ref{easyguess}(i) and Theorem~\ref{thmD} apply.
\end{proof}

\begin{lemma}\label{square-step}
Let $\omega<\kappa<\lambda$ with $\kappa$ regular and $H_\kappa(\lambda)$ true. For each limit $\beta<\lambda^+$ suppose $\mathcal C_\beta$ is a list of at most $\lambda$ clubs in $\beta$ of order type at most $\lambda$. Suppose each $\gamma\in E^{\lambda^+}_\kappa$ has a club $C$ of order type at most $\lambda$ whose restriction $C\cap\beta$ belongs to $\mathcal C_\beta$ whenever $\beta\in\acc(C)$. Then $G_\kappa(\lambda^+)$ holds.
\end{lemma}
\begin{proof}
For any such club $C$ in $\gamma$, code its domain by an injection $e_C:\gamma\to\lambda$. Fix in advance an injection $[u,v)\to\lambda$ for each $u<v<\lambda^+$. Write $C=(c_i)_{i<\operatorname{otp} C}$ in increasing order. A point in $[c_i,c_{i+1})$ is coded by $i$ and its image under the interval injection. Use a separate tag for $[0,c_0)$ and a fixed injection of all tagged pairs into $\lambda$. Thus at every accumulation point $\beta$ of $C$,
\[
              e_{C\cap\beta}=e_C\restriction\beta .
\]
Indeed, for a point below $\beta$, the interval endpoints and their indices are the same in the two club enumerations.

Fix $\mathcal H$ witnessing $H_\kappa(\lambda)$. For each limit $\beta<\lambda^+$ list the tables $e_{C'}^{-1}[h]$ for $C'\in\mathcal C_\beta$ and $h\in\mathcal H$. There are at most $\lambda$ of them per $\beta$. Index them all in $\lambda^+$ positions and take a club of $\gamma$ such that the tables at each $\beta<\gamma$ have indices below $\gamma$.

Given $\gamma$ in this club of cofinality $\kappa$ and a cofinal $X\subseteq\gamma$ of order type $\kappa$, choose $C$ as in the hypothesis and $h\in\mathcal H$ meeting $e_C[X]$ infinitely. Countably many corresponding points in $X$ are bounded below $\gamma$. Take $\beta\in\acc(C)$ above them. Coherence puts $C\cap\beta$ on the list at $\beta$, so the table $e_{C\cap\beta}^{-1}[h]$ already contains those points.
\end{proof}

For singular $\lambda$, weak square supplies exactly the required lists. For regular $\lambda>\kappa$ we use Shelah's partial square theorem \cite[Lemma~4.4(2)(a)--(c), pp.~47--48]{shelah-square}. There are sets $S_i$ for $i<\lambda$ covering the points of cofinality less than $\lambda$ in $\lambda^+$, with coherent sequences $C^i_\delta$ for $\delta\in S_i$. Take $\mathcal C_\beta=\{C^i_\beta:i<\lambda,\ \beta\in S_i\}$ at each limit $\beta$. There are at most $\lambda$ entries. Each is closed unbounded and has size less than $\lambda$, hence order type less than $\lambda$. For $\gamma\in E^{\lambda^+}_\kappa$ choose $i$ with $\gamma\in S_i$. At every accumulation point $\beta$ of $C^i_\gamma$, coherence gives $\beta\in S_i$ and $C^i_\beta=C^i_\gamma\cap\beta$. These are all the properties needed in Lemma~\ref{square-step}.

In particular, for $\lambda>\kappa$ regular, or for $\lambda>\kappa$ singular satisfying weak square, Lemmas~\ref{pullback} and~\ref{square-step} give
\[
                         G_\kappa(\lambda^+)\ \Longleftrightarrow\ H_\kappa(\lambda).
\]

\begin{corollary}\label{critical-regular}
Let $\omega<\kappa<\mu$ with $\kappa$ regular. To obtain a schedule it is necessary and sufficient to verify $G_\kappa(\nu)$ at the regular cardinals $\nu\le\mu$ on the following list.
\begin{enumerate}[label=(\roman*)]
\item $\kappa^+$ and the regular limit cardinals above $\kappa$,
\item $\lambda^+$ for singular $\lambda>\kappa$ with either $\cf\lambda=\kappa$ or $\neg\square_\lambda^*$.
\end{enumerate}
In (ii), if $\square_\lambda^*$ holds one may equivalently check $H_\kappa(\lambda)$.
\end{corollary}
\begin{proof}
Necessity follows from Theorem~\ref{exact}. For sufficiency first obtain $H_\kappa(\lambda)$ for $\kappa\le\lambda<\mu$ by induction. At $\kappa$ and at each singular of cofinality $\kappa$ use Lemma~\ref{pullback}. At all other steps every set of size $\kappa$ has a bounded part of size $\kappa$, so use the families on proper initial segments. Every successor not listed above now follows from Lemma~\ref{square-step} and the preceding paragraph. Apply Theorem~\ref{exact}.
\end{proof}

\begin{proof}[Proof of the last assertion of Theorem~\ref{thmD}]
Take $\kappa=\omega_1$. For regular $\nu$ with $\omega_1<\nu<\aleph_\omega$ apply Proposition~\ref{automatic}(i) and Lemma~\ref{easyguess}. At $\aleph_{\omega+1}$ use the assumed guessing condition. It follows from $\square^*_{\aleph_\omega}$ by Proposition~\ref{automatic}(ii) and Lemma~\ref{square-step}. At the remaining finitely many successors the predecessor is regular and Proposition~\ref{automatic}(ii) again supplies the meeting family. The preceding application of Shelah's theorem gives $G_{\omega_1}$ there.
\end{proof}

\subsection{The bound indexed by the bounding number}
\begin{lemma}\label{base-parameter}
For each uncountable regular $\kappa<\Phi$ there is an infinite $\theta<\kappa$ with $H_\theta(\kappa)$.
\end{lemma}
\begin{proof}
Induct on these regular cardinals. At $\omega_1$ use $\theta=\omega$. Every regular limit cardinal above $\omega$ is a fixed point of the aleph function, since $\cf(\aleph_\beta)=\cf\beta$ for limit $\beta$. Thus the later steps have the form $\kappa=\aleph_{\beta+1}$ with $\beta<\aleph_\beta$. Put
\[
               \theta=\max\{\aleph_1,|\beta+1|^+\}.
\]
Then $\theta$ is regular and $\theta\le\aleph_\beta<\kappa$. The inductive hypothesis at $\theta$ gives a family meeting even smaller sets, hence $H_\theta(\theta)$. Every limit cardinal strictly between $\theta$ and $\kappa$ has index less than $\theta$ and hence cofinality less than $\theta$. At those cardinals each $\theta$-element set has $\theta$ points in a proper initial segment. At the successors above $\theta$ each such set is bounded. The induction on initial segments now gives $H_\theta(\kappa)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thmE}]
Put $\kappa=\bb$. It suffices to assume $H_\theta(\kappa)$ for some infinite $\theta<\kappa$ in place of $\kappa<\Phi$, by Lemma~\ref{base-parameter}. This gives $G_\kappa(\kappa^+)$ by Lemma~\ref{easyguess}(i). It also gives $H_\kappa(\kappa)$. In the interval $(\kappa,\aleph_\kappa)$ every limit cardinal has cofinality strictly less than $\kappa$. The same induction on initial segments therefore gives
\[
                 H_\kappa(\lambda)\qquad(\kappa\le\lambda<\sspl).
\]
In particular the target size of the sets to be met has increased to $\kappa$. This is why we need no additional meeting hypothesis at a singular cardinal of smaller cofinality.

There is no regular limit cardinal in $(\kappa,\sspl]$, since even the possible last cardinal $\aleph_\kappa>\kappa$ has cofinality $\kappa$. At each remaining successor $\lambda^+$ with $\kappa<\lambda<\sspl$, use Lemma~\ref{square-step} with Shelah's lists for a regular predecessor, and with weak square for a singular predecessor. At the latter steps the corresponding $G_\kappa(\lambda^+)$ alone suffices. Apply Theorem~\ref{thmD}.
\end{proof}

\section{When the splitting number equals the continuum}\label{regular}

\begin{proposition}[Construction at a regular continuum]\label{regular-construction}
Suppose $\sspl=\cc$ and $\cc$ is regular. Then $P$ holds. If also $\aaad=\cc$, the construction gives $\pc$.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thmC} from Proposition~\ref{regular-construction}]
Mildenberger's Theorem~5.1 on p.~109 of \cite{mildenberger} states that $\sspl\le\cf(\mathfrak d)$, where $\mathfrak d$ is the least size of an eventually dominating family in $\omega^\omega$. At $\sspl=\cc$ this gives
\[
     \cc=\sspl\le\cf(\mathfrak d)\le\mathfrak d\le\cc .
\]
Consequently $\mathfrak d=\cc=\cf(\cc)$ and Proposition~\ref{regular-construction} applies.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{regular-construction}]
If $\aaad<\sspl$, a MAD family of size $\aaad$ suffices by Corral and Rodrigues \cite[Corollary~3.2]{fi}. Assume henceforth $\aaad=\sspl=\cc$.

\emph{Construction of an auxiliary MAD family.} Start with a countably infinite AD family. In a recursion of length $\cc$, consider each infinite $X\subseteq\omega$ and add an infinite subset of $X$ if $X$ is orthogonal to the current family. Interleave the following requirements, repeating each cofinally often. Here $\iota,\pi\subseteq\omega$ are infinite and $\eta$ ranges over the infinite cardinals below $\cc$. Denote the final family by $\mathcal M_0$.
\begin{enumerate}[label=(\alph*)]
\item For $(C,\iota)$ add a selector on $\iota$ orthogonal to the current family whenever possible. In the final $\mathcal M_0$, either $\cc$ distinct members hit every block on $\iota$, or a subfamily $\mathrm{Hit}_\iota$ of size $<\cc$ meets every full selector on $\iota$ infinitely in some member. One unsuccessful visit already gives such a subfamily.
\item For $(C,\pi,\eta)$ choose an infinite $\sigma\subseteq \pi$ on which every current trace is finite or cofinite, using $\sspl=\cc$. Take an inclusion-maximal AD family $\mathrm{Selectors}$ of selectors on all of $\sigma$ orthogonal to all current members. If $|\mathrm{Selectors}|>\eta$, add $\eta$ members from $\mathrm{Selectors}$. If $|\mathrm{Selectors}|\le\eta$, add all of $\mathrm{Selectors}$. In this latter case let $\mathrm{Hit}$ consist of $\mathrm{Selectors}$ and the previous members with cofinite trace on $\sigma$. Every full selector on $\sigma$ meets a member of $\mathrm{Hit}$ infinitely by maximality of $\mathrm{Selectors}$. The domains $\iota\subseteq \sigma$ admitting a selector orthogonal to $\mathrm{Hit}$ form a proper ideal containing the finite sets. For closure under unions, combine two selectors by restricting them to disjoint domain pieces. Choose a free ultrafilter on $\sigma$ disjoint from this ideal, and let $p$ be the corresponding ultrafilter on $\omega$. Every member of $\mathrm{Hit}$ is positive for $p$, so Lemma~\ref{selector-criterion} gives a $p$-limit in every AD extension.
\end{enumerate}
Regularity keeps the current family smaller than $\cc$ at every proper stage. If $C$ has no accumulation point in $\cl(\Psi(\mathcal M_0))$, each visit of type (b) therefore adds $\eta$ new members hitting every block on some infinite $\sigma\subseteq \pi$. These lists are pairwise disjoint. Since each requirement is repeated $\cc$ times, some list avoids any prescribed set of fewer than $\cc$ members.

\emph{Pairing members of $\mathcal M_0$.} In a second recursion form disjoint pairs, keeping all unused members as singletons. Any $C$ already having an accumulation point retains one by the selector criterion. For any other $C$, let $\mathrm{Used}$ be the set of previously paired members. Since $|\mathrm{Used}|<\sspl$, choose an infinite $\sigma_0$ on which their traces are all finite or cofinite. Given $\sigma_n$, stop this countable procedure if (a) supplies $\cc$ members hitting every block on $\sigma_n$. Choose any free $p$ containing $\sigma_n$ in this case. Otherwise take $\mathrm{Hit}_n=\mathrm{Hit}_{\sigma_n}$ from (a). Use (b) to choose a list $\mathrm{Partners}_n$ of size $\max(\aleph_0,|\mathrm{Hit}_n|)$ outside $\mathrm{Used}$ and all earlier lists, and infinite $\sigma_{n+1}\subseteq \sigma_n$ on which all these members hit every block.

If this continues through $\omega$ steps, put $\mathrm{Hit}=\bigcup_n \mathrm{Hit}_n$ and $\mathrm{Partners}=\bigcup_n \mathrm{Partners}_n$. The ideal of domains admitting a selector orthogonal to $\mathrm{Hit}$ contains none of the $\sigma_n$. Its dual filter together with the decreasing $\sigma_n$ extends to a free ultrafilter $p$, since no $\sigma_n$ belongs to the ideal. Every member of $\mathrm{Partners}$ is positive, $|\mathrm{Hit}|\le |\mathrm{Partners}|<\cc$, and any selector on a domain in $p$ meets some member of $\mathrm{Hit}$ infinitely. Pair each negative member of $\mathrm{Hit}\setminus \mathrm{Used}$ with a distinct member of $\mathrm{Partners}$. These endpoints are free and the negative and positive endpoints are disjoint. Given a selector on $\iota\in p$, apply the preceding assertion to its restriction to $\iota\cap \sigma_0\in p$. A negative member of $\mathrm{Used}$ has finite trace on $\sigma_0$, so cannot account for the resulting infinite intersection. Thus every selector on a domain in $p$ meets a positive group infinitely, as required.

If the countable procedure stopped, process separately each selector on a domain in its chosen $p$. If it meets no positive group infinitely yet, its range $W$ meets $\cc$ members of $\mathcal M_0$ infinitely. Indeed the family of infinite restrictions to $W$ is maximal on $W$ because $\mathcal M_0$ is MAD. If it has size less than $\aaad=\cc$, it is finite and almost covers $W$. One of these members then contains the selector's values on a domain in $p$ and is positive. From the $\cc$ candidates meeting $W$ infinitely choose a fresh endpoint and pair it with a distinct fresh endpoint from the $\cc$ full-trace members on the stopping domain $\sigma_n$. This makes the group positive and handles this selector permanently.

First visits and the individual selector tasks are interleaved by repeating all $(C,\iota,f)$ cofinally often, where $f$ is a selector on $\iota$. Only visits with a domain in the chosen ultrafilter require a pairing. Regularity keeps the number of previously used endpoints below $\cc$ at every step. Distinct groups have almost disjoint unions because the groups are finite and share no members. Every infinite subset of $\omega$ meets a member of $\mathcal M_0$ infinitely and hence meets its group infinitely. The unions therefore form an infinite MAD family. Every block sequence satisfies Lemma~\ref{selector-criterion} in the same final family. Regularity was used to keep the earlier choices below $\cc$, and $\sspl=\cc$ to decide the fewer than $\cc$ old traces on one infinite set.
If $\aaad=\cc$, this infinite MAD family has cardinality $\cc$.
\end{proof}

\section{Cardinal consequences}\label{consequences}

\begin{proof}[Proof of Corollary~\ref{headline}]
Suppose first that $\sspl<\aleph_\omega$. If $\bb<\sspl$, Proposition~\ref{automatic}(i) gives $H_\omega(\rho)$ for all $\bb\le\rho<\sspl$, so Theorem~\ref{thmB} yields $\pc$. If $\sspl=\bb$, apply Theorem~\ref{thmA}\ref{thmA-equal}. If $\sspl<\bb$, Proposition~\ref{automatic}(ii) gives $H_{\omega_1}(\sspl)$ and Section~\ref{prelim} gives $\aleph_1<\nh$. Theorem~\ref{thmA} again yields $\pc$. The same argument proves $\pc$ throughout $\sspl\le\bb$ and $\sspl<\aleph_{\omega_1}$.

If $\cc\le\aleph_{\omega+1}$, the preceding result deals with $\sspl<\aleph_\omega$. Since $\sspl\le\cc$ and $\cf(\sspl)>\omega$, the only other configuration is $\sspl=\cc=\aleph_{\omega+1}$. Here $\cc=\aleph_{\omega+1}$ is a successor cardinal and hence regular in ZFC. Proposition~\ref{regular-construction} now gives $P$ directly, independently of Mildenberger's inequality.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{endpt}]
Proposition~\ref{automatic}(iii) supplies $H_{\omega_1}(\rho)$ for every $\aleph_1\le\rho<\aleph_{\omega_1\cdot2}$. At equality use Theorem~\ref{thmA}\ref{thmA-equal}. When $\sspl<\bb$, apply Theorem~\ref{thmA}\ref{thmA-strict} with $\theta=\aleph_1<\nh$. When $\bb<\sspl$, apply Theorem~\ref{thmB} with $\theta=\aleph_1<\bb$. Each case yields $\pc$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{square-range}]
By Lemma~\ref{square-step}, $\square^*_{\aleph_\omega}$ suffices for $G_{\omega_1}(\aleph_{\omega+1})$. Assume the latter and first let $\sspl<\aleph_{\omega\cdot2}$. If $\sspl\le\bb$ or $\sspl<\aleph_\omega$, Corollary~\ref{headline} applies. If $\aleph_1<\bb<\sspl$, apply Proposition~\ref{automatic}(ii) and Theorem~\ref{thmB} with $\theta=\aleph_1$. In the remaining case $\bb=\aleph_1$ and $\sspl=\aleph_{\omega+n}$ for $1\le n<\omega$, since $\cf(\sspl)>\omega$. Theorem~\ref{thmD} gives $\pc$. If $\cc\le\aleph_{\omega\cdot2+1}$, the only additional possibility is $\sspl=\cc=\aleph_{\omega\cdot2+1}$. Proposition~\ref{regular-construction} applies at that regular continuum.
\end{proof}

\subsection{Limits above the first fixed point}

There is a useful simplification at a regular limit $\nu$. If $\kappa<\nu$ is regular and $k(\rho)=\rho$ for cofinally many infinite cardinals $\rho<\nu$, then $k(\sigma)<\nu$ for every infinite $\sigma<\nu$, by monotonicity. We state the criterion in terms of exceptional limits.

\begin{proposition}\label{bounded-schedule}
Suppose $\aleph_1=\bb<\mu=\sspl$. Assume the following.
\begin{enumerate}[label=(\roman*)]
\item $H_{\omega_1}(\lambda)$ holds at every cardinal $\aleph_1<\lambda<\mu$.
\item $\square^*_\lambda$ holds at every singular cardinal $\lambda<\mu$.
\item Let $E$ consist of the limit cardinals $\gamma<\mu$ of cofinality $\omega_1$ for which the infinite $\rho<\gamma$ with $k(\rho)=\rho$ are bounded in $\gamma$. There is an injection $j:E\to\mu$ with $j(\gamma)<\gamma$ for every $\gamma\in E$.
\end{enumerate}
Then $\pc$ holds. In (ii) the lists of Lemma~\ref{square-step} at each such predecessor already suffice.
\end{proposition}
\begin{proof}
We verify Theorem~\ref{thmD} with $\kappa=\omega_1$. At $\aleph_2$ use $k(\omega_1)=\aleph_1$ and Lemma~\ref{easyguess}. At a successor of a larger cardinal use (i) and Lemma~\ref{square-step}, with Shelah's lists at regular predecessors and (ii) at singular ones.

Suppose $\nu\le\mu$ is a regular limit cardinal. Then $E\cap\nu$ is nonstationary in $\nu$, since the injection in (iii) would otherwise contradict the pressing down lemma. At each infinite cardinal $\rho<\nu$ with $k(\rho)=\rho$, take an inclusion-cofinal family in $[\rho]^\omega$ of size $\rho$. Enumerate all these families in $\nu$ positions. Take a club of limit cardinals $\gamma<\nu$ avoiding $E$, closed so that every family for $\rho<\gamma$ has all indices below $\gamma$. If $\cf\gamma=\omega_1$ and $X$ is cofinal of type $\omega_1$ in $\gamma$, its first $\omega$ terms lie below some such $\rho<\gamma$. A table for $\rho$ contains them, giving $G_{\omega_1}(\nu)$.
\end{proof}

\begin{corollary}\label{first-limit-extension}
Suppose $\bb=\aleph_1<\sspl$ and weak square holds at every singular cardinal strictly below $\sspl$. Put $\tau=\aleph_{\omega_1}$.
\begin{enumerate}[label=(\alph*)]
\item If $\sspl\le\tau$, then $\pc$ holds. If $H_{\omega_1}(\tau)$ holds, this extends to $\sspl\le\aleph_{\omega_1\cdot2}$.
\item Let $\Lambda$ be the first fixed point of the aleph function of cofinality $\omega_1$. If $\sspl\le\Lambda$, it suffices for $\pc$ that $H_{\omega_1}(\lambda)$ hold at every singular $\lambda<\sspl$ of cofinality $\omega_1$.
\end{enumerate}
\end{corollary}
\begin{proof}
Write $\mu=\sspl$. To prove (b), if $\gamma=\aleph_\alpha<\mu$ is a limit cardinal of cofinality $\omega_1$, then $\alpha<\gamma$ by the choice of $\Lambda$. Sending $\aleph_\alpha$ to $\alpha$ supplies the injection in Proposition~\ref{bounded-schedule}(iii). For (i), induct on cardinals below $\mu$ starting with the countable initial segments at $\aleph_1$. At cofinality greater than $\omega_1$ every $\omega_1$-element subset is bounded. At cofinality $\omega$ it has uncountable intersection with a proper initial segment. In either case combine the families on all proper initial segments as in Proposition~\ref{automatic}. The remaining cardinals are exactly those covered by the meeting hypothesis of (b).

For (a), below $\tau$ there are no limit cardinals of cofinality $\omega_1$. Below $\aleph_{\omega_1\cdot2}$ there is exactly one, namely $\tau$. These assertions follow by continuity of the aleph function and the cofinalities of its limit indices in the two ranges. Both upper endpoints are smaller than $\Lambda$ because no ordinal of cofinality $\omega_1$ indexing a cardinal in these ranges is equal to that cardinal. Thus (b) gives both assertions of (a). No meeting hypothesis at either upper endpoint is required.
\end{proof}

\section{A necessary ladder system under countable covering}\label{ladders}

A ladder on $\delta\in E^\nu_\kappa$ will mean a cofinal subset $A_\delta$ of $\delta$ of order type $\kappa$. We refine the ladder argument of \cite[Theorem~7.4]{cs}. In our application $\nu$ can be strictly below the continuum, so one cannot count all the possible infinite intersections with a fixed countable set by a cardinal smaller than $\nu$.

\begin{theorem}\label{ladder-test}
Let $\omega<\kappa<\nu$ be regular. Assume $k(\nu)=\nu$ and $k(\kappa)<\nu$. Then $G_\kappa(\nu)$ fails if and only if there are a stationary set $S\subseteq E^\nu_\kappa$ and ladders $(A_\delta)_{\delta\in S}$ such that
\begin{enumerate}[label=(\roman*)]
\item distinct ladders have finite intersection,
\item for every countable $D\subseteq\nu$,
\begin{equation}\label{boundedhits}
      \sup\{\delta\in S: |D\cap A_\delta|=\aleph_0\}<\nu .
\end{equation}
\end{enumerate}
In the direction from ladders to failure, condition \eqref{boundedhits} alone suffices, without either covering hypothesis.
\end{theorem}
\begin{proof}
Given such ladders and proposed tables $D_\xi$ for $\xi<\nu$, let $f(\xi)$ be the supremum of $\delta+1$ over ladders meeting $D_\xi$ infinitely. At every $\delta\in S$ closed under $f$, all tables of index below $\delta$ meet $A_\delta$ only finitely. These $\delta$ meet every club.

Conversely, fix an inclusion-cofinal sequence $(D_\xi)_{\xi<\nu}$ in $[\nu]^\omega$. Since it fails to witness $G_\kappa(\nu)$ on every club, there is a stationary $S_0\subseteq E^\nu_\kappa$ on which we can choose ladders with
\[
                   \xi<\delta\ \Longrightarrow\
                   |D_\xi\cap A_\delta|<\omega .
\]
If $D\subseteq D_\xi$ then every ladder meeting $D$ infinitely has index at most $\xi$, giving \eqref{boundedhits}.

For each $\gamma\in S_0$ choose an inclusion-cofinal family of at most $k(\kappa)$ countable subsets of $A_\gamma$. For each of these sets choose a table containing it. By $k(\kappa)<\nu$ and regularity, all indices chosen for $\gamma$ lie below a common $g(\gamma)<\nu$. Restrict $S_0$ to a club closed under $g$. For $\gamma<\delta$ in the resulting $S$, any infinite intersection of their ladders would have a countably infinite subset covered by a table of index below $\delta$, which is impossible.
\end{proof}

For $\kappa=\omega_1$ countable initial segments of each ladder suffice. When $\cc<\nu$, (i) already implies (ii), since each $D$ admits at most $\cc$ different infinite intersections and no two of them can coincide. At larger continuum we keep (ii) explicit.

\begin{proposition}\label{larger-sets}
Condition \eqref{boundedhits} extends to every infinite $D\subseteq\nu$ with $k(|D|)<\nu$. If $\nu=\chi^+$, it cannot hold for every $D$ of size $\chi$. A ccc extension preserves the displayed condition for countable sets, and preserves the stationary set and the finite intersections.
\end{proposition}
\begin{proof}
For the first assertion take an inclusion-cofinal family on $[D]^\omega$ and use regularity of $\nu$ to bound the union of fewer than $\nu$ bounded sets. For the second, the supremum of the first $\omega$ elements of $A_\delta$, plus one, is regressive on $S$. The pressing down lemma gives a fixed bound below $\nu$ for stationarily many of these initial parts. Enlarge the corresponding initial segment to size $\chi$. Finally ccc forcing preserves stationarity at regular uncountable cardinals and covers every new countable set of ordinals by a ground-model countable set. For the latter fact take the possible values of each term of an enumeration along a countable deciding antichain. This transfers \eqref{boundedhits} to the extension.
\end{proof}

\begin{corollary}\label{first-ladder}
Suppose $\bb=\aleph_1$, $\sspl=\aleph_{\omega+1}$ and $k(\aleph_\omega)=\aleph_{\omega+1}$. If $\pc$ fails, then at $\nu=\aleph_{\omega+1}$ there is a stationary family of pairwise finitely intersecting ladders of order type $\omega_1$ satisfying \eqref{boundedhits} for every $D$ of size less than $\aleph_\omega$.
\end{corollary}
\begin{proof}
Every countable subset of $\nu$ is bounded, so the hypothesis gives $k(\nu)=\nu$ by taking families on all proper initial segments. Apply Theorem~\ref{thmD}, Theorem~\ref{ladder-test} and Propositions~\ref{automatic}(i) and~\ref{larger-sets}.
\end{proof}

For the global statement we use only the following countable covering equalities, a consequence of Shelah's Strong Hypothesis \cite[Section~6]{cs}.
\begin{equation}\label{ccov}
              k(\rho)\le \rho^+\qquad\text{for every infinite cardinal }\rho .
\end{equation}
Then $k(\rho)=\rho$ if $\cf\rho>\omega$, by taking families on proper initial segments and using that a cofinal family covers $\rho$. It follows that $H_{\omega_1}(\rho)$ holds at every uncountable cardinal. At cofinality $\omega$, exhaust the cardinal by countably many successors and use the fact that an uncountable set meets one of them uncountably.

\begin{theorem}\label{global-ladder}
Assume \eqref{ccov}. If $\pc$ fails, then $\bb=\aleph_1<\sspl$ and there is a singular $\chi<\sspl$ of cofinality $\omega$ with
\[
           \neg G_{\omega_1}(\chi^+),\qquad \neg\square^*_\chi .
\]
At this same $\chi^+$ there is a stationary family of pairwise finitely intersecting ladders of order type $\omega_1$ satisfying \eqref{boundedhits} for all $D$ of size less than $\chi$. If $P$ fails, one also has $\sspl\le\aaad$ and $\sspl<\cc$.
\end{theorem}
\begin{proof}
By Theorems~\ref{thmA} and~\ref{thmB}, using $\aleph_1<\nh$, only $\bb=\aleph_1<\sspl$ remains. Theorem~\ref{thmD} gives a regular $\omega_1<\nu\le\sspl$ where guessing fails. At a regular limit $\nu$ or the successor of a cardinal of uncountable cofinality, \eqref{ccov} gives $k(\rho)<\nu$ for each infinite $\rho<\nu$, contradicting Lemma~\ref{easyguess}(ii). Hence $\nu=\chi^+$ as asserted. By Lemma~\ref{square-step} and $H_{\omega_1}(\chi)$ this $\chi$ fails weak square. Apply Theorem~\ref{ladder-test} and Proposition~\ref{larger-sets}, since $k(\chi^+)=\chi^+$ and $k(\rho)<\chi^+$ for all infinite $\rho<\chi$. The final two restrictions follow from \cite[Corollary~3.2]{fi} and Theorem~\ref{thmC}.
\end{proof}
The existence of such ladders rules out the indicated schedule. Producing them alone would not give a block sequence without an accumulation point for each MAD family.

\section{Inner-model consequences of failure}\label{lower}

We separate two uses of core models. The first supplies square at singular cardinals. The second bounds the size of a family covering the countable subsets of each cardinal. In the second argument it is essential that the Prikry system can be fixed before the countable set is given.

\subsection{Square under the anti-Woodin hypothesis}
\begin{lemma}\label{inner-square}
If there is no proper class inner model with a Woodin cardinal, $\square_\lambda$ holds at every singular cardinal $\lambda$ of $V$. In particular $\square^*_\lambda$ holds there, as required in Proposition~\ref{bounded-schedule}(ii).
\end{lemma}
\begin{proof}
Assume there is no proper class inner model with a Woodin cardinal. Jensen and Steel then construct a definable transitive proper class premouse $K$ satisfying ZFC \cite[Theorem~1.1(1)]{jensen-steel}. Part~(5) of the same theorem gives $\cf^V(\theta)\ge|\theta|^V$ for every $K$-successor cardinal $\theta\ge\omega_2^V$. To see its consequence here, take $\theta=(\lambda^+)^K$, where $\lambda$ is singular in $V$. We have $\lambda<\theta\le\lambda^+$. If $\theta<\lambda^+$, then $|\theta|^V=\lambda$. The cofinality of $\theta$ is regular, so it would be strictly below the singular cardinal $\lambda$, contradicting (5). Thus $(\lambda^+)^K=\lambda^+$, including when $K$ regards $\lambda$ as regular.

The model $K$ satisfies Jensen square at all its infinite cardinals \cite[discussion following Theorem~1.1]{jensen-steel}, \cite[Theorem~2]{sz-square}. Take its $\square_\lambda$ sequence. The preceding equality gives it the full length $\lambda^+$ in $V$. The clubs, their order types and their coherence are absolute. A club threading the sequence in $V$ would have order type $\lambda^+$, and its initial segment of order type $\lambda+\omega$ would have to be one of the square clubs. Every such club has order type at most $\lambda$. This proves full square. Taking singleton lists gives the weak square used in the construction.
\end{proof}

\subsection{Countable covering from the short core model}
\begin{lemma}\label{short-covering}
If $\zlong$ does not exist, \eqref{ccov} holds.
\end{lemma}
\begin{proof}
Use Koepke's canonical short core model $K=K[U_{\mathrm{can}}]$. It is an inner model satisfying GCH \cite[Theorems~3.2 and~3.7, Definition~3.15]{koepke}. In this proof cardinalities are taken in $V$ unless marked otherwise.

Induct on the infinite cardinal $\rho$. We have $k(\omega)=1$. If $\cf\rho>\omega$, every countable subset of $\rho$ is bounded. By the inductive bound on each smaller cardinal, at most $\rho$ countable sets suffice on each proper initial segment. Their union witnesses $k(\rho)\le\rho$.

Now suppose $\rho>\omega$ and $\cf\rho=\omega$. It will suffice to cover $[\rho]^\omega$ by inclusion using at most $\rho^+$ sets $Z\subseteq\rho$ of size strictly less than $\rho$. For each infinite candidate of size $\sigma<\rho$, the induction then supplies at most $\sigma^+\le\rho$ countable subsets cofinal in $[Z]^\omega$.

Write $D=\operatorname{dom}(U_{\mathrm{can}})$. If $D$ is empty or $\rho<\min D$, then $\sup(D\cap(\rho+1))<\rho$. Apply \cite[Theorem~3.19, p.~188]{koepke} at $\rho$ to a countably infinite $x\subseteq\rho$. Its size is regular and less than $\rho$, and $\rho\ge\aleph_2$. Intersect the resulting cover with $\rho$ to obtain $Z\in K$ of $K$-size below $\rho$ containing $x$. Every $V$-cardinal is a $K$-cardinal, so the number of candidates is at most $(2^\rho)^K=(\rho^+)^K\le\rho^+$.

Otherwise put $d=|\otp D|$. Under the nonexistence of $\zlong$, the order type of the canonical sequence is below its first measurable cardinal \cite[proof of Lemma~3.2, p.~9 of the preprint]{koepke-schindler}. Hence $d<\rho$. As $\rho$ is singular, $d^{++}\le\rho$. Fix the Prikry system $C$ of \cite[Definition~3.22 and Theorem~3.23, p.~189]{koepke}. Its union $\overline C=\bigcup_{\xi\in D}C(\xi)$ has size at most $\aleph_0\cdot d<\rho$. For every $x\in[\rho]^\omega$ that theorem gives $\gamma<\rho$ and $f:\rho^{<\omega}\to\rho$ in $K$ with
\[
          x\subseteq f\big[(\gamma\cup(\overline C\cap\rho))^{<\omega}\big].
\]
Here we have enlarged the allowed tuples to all finite tuples from the displayed set. The image has size below $\rho$. There are at most $(2^\rho)^K\le\rho^+$ choices of $f$, by coding its graph in $K$, and $\rho$ choices of $\gamma$. The system $C$ is common to all of them. This gives the asserted cover and finishes the induction.
\end{proof}

\begin{lemma}\label{woodin-long}
If an inner model has a Woodin cardinal, then $\zlong$ exists.
\end{lemma}
\begin{proof}
Work first in such an inner model $W$. A Woodin cardinal is inaccessible and a limit of measurable cardinals \cite[Chapter~34]{jech}. Starting with a measurable $\chi$ below it, choose a strictly increasing sequence of measurable cardinals of order type $\chi$ starting at $\chi$, still below the Woodin cardinal. Choose normal measures and form the simple predicate $F$ of their pairs as in \cite[Definition~2.1]{koepke}.

Take a sufficiently high Jensen level $M=J_\zeta[F]$ above the supremum of the sequence. The ordinal domain of $F$ is visible in $M$ via the pairs $(\xi,\xi)$. Each measure restricted to the subsets in $M$ is an ultrafilter there. The intersections and diagonal intersections for sequences in $M$ are computed by the same bounded definitions as in $W$. Thus $M$ sees a sequence of measures, giving a premouse over the empty predicate. In $W$ the predicate is countably complete. By \cite[Theorem~2.6(i)]{koepke} the premouse is iterable there.

To transfer this last assertion choose by reflection a transitive rank segment of $W$ containing $F,M$ and every ordinal below $\omega_1^V$, satisfying the finite fragment of ZFC in \cite[Theorem~2.7]{koepke} and reflecting the assertion of iterability. That theorem gives iterability in $V$. In the terminology of \cite[Definition~2.9(i)]{koepke}, shortness would require the order type of the measurable indices below each ordinal in $M$ to be strictly less than the first measurable index. An ordinal in $M$ above the chosen sequence already sees order type $\chi$, and the first index is $\chi$. This violates shortness. Apply \cite[Definition~2.13]{koepke}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thmF}]
If $\zlong$ does not exist, Lemma~\ref{short-covering} gives \eqref{ccov}. Lemmas~\ref{woodin-long} and~\ref{inner-square} give weak square at every singular cardinal. By Theorem~\ref{global-ladder} this excludes $\neg\pc$. Koepke's Theorem~2.14 \cite[p.~186]{koepke} gives the stated inner models for each ordinal $\alpha$ from $\zlong$. Taking a model with two measurable cardinals recovers $0^\dagger$ by Solovay's theorem \cite[Theorem~1.9]{zero-dagger}. Its real code remains a sharp in $V$ since the term models for ordinal lengths have well-foundedness ranks in the inner model.

For the Woodin assertion assume instead that there is no inner model with a Woodin cardinal. Apply Lemma~\ref{inner-square} and Theorem~\ref{thmE}. This implication puts no restriction on the continuum.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{inner-bounds}]
Put $\tau=\aleph_{\omega_1}$. First assume there is no proper class inner model with a Woodin cardinal. Lemma~\ref{inner-square} and Corollary~\ref{first-limit-extension} give $\pc$ when $\bb=\aleph_1<\sspl\le\tau$. If $\aleph_1<\bb<\sspl\le\tau$, Proposition~\ref{automatic}(ii) and Theorem~\ref{thmB} give $\pc$. For $\sspl<\tau$ and $\sspl\le\bb$, use Corollary~\ref{headline}. These cases give $\pc$ for $\sspl<\tau$ and also for $\bb<\sspl=\tau$, with no bound on $\cc$.

Now suppose $\cc\le\tau^+$. Equality $\bb=\tau$ is impossible because $\bb$ is regular and $\tau$ is singular. If $\sspl=\tau<\bb$, then $\bb=\cc=\tau^+$ and \cite{ry} gives $\pc$. The only remaining possibility is $\sspl=\cc=\tau^+$, handled by Proposition~\ref{regular-construction}. This proves the assertion concerning a Woodin cardinal.
\end{proof}

\subsection{How large a failure of countable covering is required?}
The following consequence does not need an upper bound on $\sspl$. In the ordering $\bb<\sspl$, the index in the lower bound can grow with $\bb$.

\begin{proposition}\label{countable-obstruction}
Assume $\neg\pc$ and that there is no inner model with a Woodin cardinal. Then some singular cardinal $\eta<\sspl$ satisfies
\[
      \cf\eta=\omega,\qquad k(\eta)>\max\{\eta^+,\aleph_{\omega_1}\}.
\]
If $\bb<\Phi$ and $\bb<\sspl$, one can require
\[
                    k(\eta)>\max\{\eta^+,\aleph_{\bb}\}.
\]
\end{proposition}

\begin{proof}
We will use two elementary observations. First, if $k(\lambda)>\lambda$ and $\cf\lambda>\omega$, the least infinite $\eta\le\lambda$ with $k(\eta)>\lambda$ has countable cofinality and is strictly less than $\lambda$. Otherwise the families on the proper initial segments of $\eta$ together have size at most $\lambda$ and are cofinal. Second, if $H_\sigma(\lambda)$ fails with $\sigma$ uncountable regular, then $k(\lambda)>\lambda$. The least such failure above a successful base $\sigma$ occurs at a singular cardinal of cofinality $\sigma$, by the induction on initial segments.

First let $\kappa=\bb<\Phi$ and $\kappa<\sspl$. Suppose some $H_\kappa(\lambda)$ fails for $\kappa\le\lambda<\sspl$. The base holds by Lemma~\ref{base-parameter}. Choose the least failure. It has cofinality $\kappa$ and is singular, so $\lambda\ge\aleph_\kappa$ by continuity of the aleph function. Apply the first observation. Then $k(\eta)>\lambda$ and $\eta^+<\lambda$.

Otherwise all these meeting families exist. By Theorem~\ref{thmD} some regular $\kappa<\nu\le\sspl$ fails $G_\kappa(\nu)$. The successor $\kappa^+$ is excluded by Lemmas~\ref{base-parameter} and~\ref{easyguess}. All higher successors are excluded by Lemmas~\ref{square-step} and~\ref{inner-square} and the regular-predecessor case of Shelah's theorem. Hence $\nu$ is a regular limit cardinal, so $\nu=\aleph_\nu>\aleph_\kappa$. By Lemma~\ref{easyguess}(ii) choose the least infinite $\eta<\nu$ with $k(\eta)\ge\nu$. It must have countable cofinality. Otherwise $\eta$ families of sizes less than $\nu$ would suffice by regularity of $\nu$. This gives the stronger bound since $\eta^+<\nu$.

For the remaining cases equality $\bb=\sspl$ is impossible by Theorem~\ref{thmA}. If $\sspl<\bb$, Theorem~\ref{thmA} implies failure of $H_{\omega_1}(\sspl)$. If $\Phi\le\bb<\sspl$, Theorem~\ref{thmB} implies failure of $H_{\omega_1}(\lambda)$ at some $\lambda<\sspl$. In either case the least failure at or above $\omega_1$ is a singular $\lambda\ge\aleph_{\omega_1}$ of cofinality $\omega_1$. The observations give the first bound.
\end{proof}

\section{Limits of the method and open questions}\label{limits}
\begin{center}
\begin{minipage}{\linewidth}
\refstepcounter{table}\label{gaps}
\centering\small
\textbf{Table \thetable. First cases left by the bounds for $P$.}\par\smallskip
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.28}
\begin{tabular}{|p{.228\linewidth}|p{.284\linewidth}|p{.393\linewidth}|}
\hline
\textbf{First case} & \textbf{Sufficient condition} & \textbf{Necessary for failure of $P$}\\
\hline
$\bb=\aleph_1$\newline $\sspl=\aleph_{\omega+1}$
& $G_{\omega_1}(\aleph_{\omega+1})$, in particular $\square^*_{\aleph_\omega}$ & Failure of both principles and an inner model with a Woodin cardinal. If $k(\aleph_\omega)=\aleph_{\omega+1}$, also the ladders of Corollary~\ref{first-ladder}.\\
\hline
$\sspl=\aleph_{\omega_1}<\bb$
& $H_{\omega_1}(\aleph_{\omega_1})$ & A singular $\eta<\sspl$ with $\cf\eta=\omega$ and \mbox{$k(\eta)\ge\sspl^+$} (Proposition~\ref{pcf-frontier}).\\
\hline
\end{tabular}
\end{minipage}
\end{center}

Corollary~\ref{headline} implies that any counterexample to $P$ has $\cc\ge\aleph_{\omega+2}$. At arbitrary heights Theorem~\ref{thmC} excludes $\sspl=\cc$, using Mildenberger's inequality to obtain regularity when it is not already given. Together with Table~\ref{regions} these results leave only
\[
   \max\{\bb,\sspl\}<\cc,\qquad \bb\ne\sspl,\qquad \sspl\le\aaad .
\]
A counterexample would also have $\mathfrak{ap}<\cc$, $\neg\diamondsuit(\bb)$ by \cite{examples}, and $\nh\le\cc$ by \cite[Theorem~2.4]{ghrtt}. By Theorem~\ref{thmF} it entails $\zlong$, and by \cite[Theorem~1.1]{obstacles} it requires $\operatorname{cov}(\mathfrak D_{\rm fin})\ge\sspl$. In the second row of Table~\ref{gaps}, that theorem also requires a family of $\aleph_1$ tall P-ideals with non-tall intersection. Here an ideal is tall if every infinite set contains an infinite member of the ideal, and is a P-ideal if each countable subfamily has an upper bound in the ideal modulo finite sets.

\subsection{Bounds at the two endpoints}

\begin{proposition}\label{diag-end}
In ZFC, $H_\omega(\aleph_\omega)$ fails.
\end{proposition}
\begin{proof}
Write any proposed family of at most $\aleph_\omega$ countable sets as an increasing union of families $\mathcal H_n$ with $|\mathcal H_n|\le\aleph_n$. Choose distinct $x_n<\aleph_\omega$ outside $\bigcup\mathcal H_n$. Each proposed set belongs to some $\mathcal H_m$ and misses $x_n$ for all $n\ge m$.
\end{proof}

\begin{proposition}\label{endpoint-bounds}
In ZFC, $\sspl\le\delta$. If $\cf(\sspl)=\aleph_1$ and $\cc>\aleph_1$, then
\[
  \mathfrak p=\mathfrak h=\aleph_1,\qquad \nh=\aleph_2 .
\]
\end{proposition}
\begin{proof}
Apply Lemma~\ref{thin} to the entire triangular array from Section~\ref{prelim}. For every family of fewer than $\sspl$ sets of bounded column width the lemma produces an infinite set meeting each member only finitely. Such a family cannot witness the definition of $\delta$.

Write $\mathfrak h$ for the least size of a family of dense open subsets of $([\omega]^\omega,\subseteq^*)$ with empty intersection and $\mathfrak p$ for the least size of a family with the strong finite intersection property and no infinite pseudointersection. If $\cf(\sspl)=\aleph_1$, write a splitting family as an increasing union of $\omega_1$ subfamilies of size less than $\sspl$. For each subfamily the infinite sets unsplit by all its members form a dense open set. Density follows by pulling the subfamily back to any infinite domain by a bijection with $\omega$. These dense open sets have empty intersection. Thus $\mathfrak h=\aleph_1$ and $\mathfrak p=\aleph_1$ by $\aleph_1\le\mathfrak p\le\mathfrak h$.

Balcar, Pelant and Simon \cite[Main Theorem~3.5(i), p.~16]{bps} prove that if $\mathfrak h<\cc$, then $\mathfrak h\le\nh\le\mathfrak h^+$. Their $\kappa(N^*)$ is the distributivity number of $\Pow(\omega)/\fin$, denoted here by $\mathfrak h$ \cite[pp.~12--13]{bps}. Combining their upper bound with $\aleph_1<\nh$ from Section~\ref{prelim} gives $\nh=\aleph_2$.
\end{proof}

\subsection{The existence questions}

\begin{question}\label{gap-b}
Do $\bb=\aleph_1$, $\sspl=\aleph_{\omega+1}<\cc$, and $\sspl\le\aaad$ together imply $P$ in ZFC?
\end{question}
Corollary~\ref{headline} settles $\sspl<\aleph_\omega$, and $\cf(\sspl)>\omega$ excludes $\sspl=\aleph_\omega$. If $\aleph_1<\bb<\sspl\le\aleph_{\omega_1}$, Proposition~\ref{automatic}(ii) supplies $H_{\omega_1}(\rho)$ at every $\bb\le\rho<\sspl$, so Theorem~\ref{thmB} applies. At the least possible continuum for a counterexample, $\cc=\aleph_{\omega+2}$, these facts and Theorem~\ref{thmA} leave exactly the values of $\bb$ and $\sspl$ in the question.

Here the only parameter in Theorem~\ref{thmB} is $\theta=\aleph_0$, and Proposition~\ref{diag-end} rules out its hypothesis. On a constant segment with at least $\omega_1$ coordinates of first disagreement, let $X$ consist of the first $\omega_1$ of them. Section~\ref{longcase} requires a countable table meeting $X$ infinitely, with its tests scheduled strictly before $\sup X$. Theorem~\ref{exact} pinpoints the remaining condition as $G_{\omega_1}(\aleph_{\omega+1})$, since the lower regular cardinals are handled by Proposition~\ref{automatic}(i) and Lemma~\ref{easyguess}. A counterexample would therefore require $\neg\square^*_{\aleph_\omega}$ and, by Lemma~\ref{inner-square}, a proper class inner model with a Woodin cardinal, regardless of the value of $\cc$.

From GCH and an increasing $\omega$-sequence of supercompact cardinals, Sinapova \cite[Theorem~1]{sinapova-tree} obtains the tree property at $\aleph_{\omega+1}$. It excludes the special $\aleph_{\omega+1}$-Aronszajn tree supplied by $\square^*_{\aleph_\omega}$. Her GCH model satisfies $P$ by Corollary~\ref{headline}. A counterexample still requires this square failure together with the cardinal values of Question~\ref{gap-b} and, for each MAD family, a block sequence without a hyperspace accumulation point.

\begin{question}\label{gap-a}
Does $\sspl=\aleph_{\omega_1}<\bb<\cc$ imply $P$ in ZFC?
\end{question}
Corollary~\ref{headline} settles this ordering for $\sspl<\aleph_{\omega_1}$. The earlier result \cite[Theorem~1]{ye} gives $P$ if $\sspl<\delta$ or $w\le\delta<\bb$. Since $\sspl\le\delta$ by Proposition~\ref{endpoint-bounds}, only $\sspl=\delta<w$ can remain in this ordering.

Write $\tau=\aleph_{\omega_1}=\sspl$. Proposition~\ref{endpoint-bounds} shows that the two eligible cardinals in Theorem~\ref{thmA}\ref{thmA-strict} are $\aleph_0$ and $\aleph_1$. Since $H_\omega(\tau)$ implies $H_{\omega_1}(\tau)$, its meeting hypothesis at this endpoint is equivalent to $H_{\omega_1}(\tau)$. Proposition~\ref{automatic}(ii) supplies the countable sets needed for bounded $\aleph_1$-element subsets of $\tau$ by taking the union of the families on its proper initial segments. Every unbounded $\aleph_1$-element subset contains a cofinal subset of order type $\omega_1$. The remaining requirement for this proof is a family of at most $\tau$ countable subsets of $\tau$ such that each such cofinal set has infinite intersection with one of them.

Proposition~\ref{cofinal-source} gives one sufficient condition. Another is $\operatorname{cof}([\tau]^\omega,\subseteq)=\tau$, since every cofinal set of order type $\omega_1$ has a countably infinite subset. One can locate the necessary failure of countable covering strictly below this endpoint.

\begin{proposition}\label{pcf-frontier}
Write $k(\rho)=\operatorname{cof}([\rho]^\omega,\subseteq)$. If $\sspl=\tau=\aleph_{\omega_1}<\bb$ and $P$ fails, there is a singular $\eta<\tau$ of cofinality $\omega$ with
\[
                       k(\eta)\ge\tau^+>\eta^+ .
\]
\end{proposition}
\begin{proof}
If $k(\tau)\le\tau$, a cofinal family witnesses $H_{\omega_1}(\tau)$, so Theorem~\ref{thmA}\ref{thmA-strict} gives $\pc$. Otherwise let $\eta\le\tau$ be the least infinite cardinal with $k(\eta)>\tau$. We have $k(\omega)=1$. If $\cf\eta>\omega$, every countable subset of $\eta$ is bounded. For each infinite ordinal $\alpha<\eta$, transfer an inclusion-cofinal family of size at most $\tau$ to $[\alpha]^\omega$ along a bijection with $|\alpha|$. Their union is cofinal in $[\eta]^\omega$ and has size at most $\eta\cdot\tau=\tau$, a contradiction. Thus $\cf\eta=\omega$, and $\eta<\tau$ since $\cf\tau=\omega_1$. The cardinal $\tau$ is a limit cardinal, so $\eta^+<\tau$.
\end{proof}
The companion manuscript \cite[Corollary~1.1]{singular} studies this endpoint by a different construction. If $\bb=\tau^+$ and $\cc=\tau^{+n}$ for an integer $2\le n<\omega$, it suffices there to use at most $\tau^+$ countable sets on $\tau$ meeting every uncountable subset infinitely. In that range the same least-cardinal argument strengthens $k(\eta)\ge\tau^+$ to $k(\eta)\ge\tau^{++}$ under failure. More generally, in the absence of an inner model with a Woodin cardinal and for $\tau<\bb\le\cc<\tau^{+\omega_1}$, the corresponding bound on the number of countable sets is $\bb$ \cite[Theorem~8.3]{singular}. Here $\tau^{+\alpha}$ denotes the $\alpha$th cardinal successor of $\tau$, taking suprema at limits. None of the proofs above depends on this comparison.

In particular a counterexample at this endpoint violates the countable covering equality $k(\eta)=\eta^+$ at a singular cardinal of countable cofinality below the splitting number. Since $\eta<\tau<2^{\aleph_0}$ in this configuration, $\eta$ cannot be a strong limit in the final universe.

There is a restriction on constructing such a model by ccc forcing. For every infinite ground-model cardinal $\eta$, a ccc extension preserves $k(\eta)$. Indeed, each name for a countable subset of $\eta$ is forced to be included in a countable ground-model set. Take the union of the possible values of its enumerating function over countably many countable deciding antichains. This keeps every ground-model cofinal family cofinal. Conversely, suppose a condition forces that a sequence of length $\nu$ is cofinal. Take a ground-model countable cover for each name in the sequence below that condition. Every ground-model countable set is included in one of these covers, since an extension of the condition decides a witnessing index. Thus the $\nu$ covers are already cofinal in the ground model. In particular, a ccc iteration used to adjust $\bb,\sspl$ and $\cc$ must start with the large value of $k(\eta)$ required by Proposition~\ref{pcf-frontier}.

One possible starting assumption for this arithmetic step is a ground-model strong limit $\eta<\tau$ of countable cofinality with $2^\eta\ge\tau^+$. Then $k(\eta)=2^\eta$. Indeed, restriction to a countable cofinal sequence of smaller cardinals gives $2^\eta=\eta^{\aleph_0}$, and each countable set covers at most $2^{\aleph_0}<\eta$ countable subsets. The preservation argument carries this value of $k(\eta)$ into a ccc extension even if its continuum exceeds $\tau$.

Suppose the ground model has a witness $\eta$ as in Proposition~\ref{pcf-frontier}, with $2^{\aleph_0}<\eta$ and $2^{\aleph_1}<\tau$. The proposed strong-limit hypothesis supplies both inequalities. Writing $\eta=\aleph_\alpha$, we have a countably infinite limit index $\alpha$, so $\aleph_{|\alpha|^+}=\tau$ and $\eta^{|\alpha|}\ge k(\eta)>\tau$. Gitik, Schindler and Shelah \cite[Theorem~1.1]{gss-pcf} therefore give $M_n^\#(X)$ for every $n<\omega$ and every bounded $X\subseteq\tau$ in that ground model. In the final universe of Question~\ref{gap-a}, $2^{\aleph_0}>\tau$. The existence of a counterexample there remains open.

\section*{Acknowledgement of AI assistance}
OpenAI models assisted with the development and checking of the arguments and the preparation of the manuscript. The use of countable sets indexed before a given supremum in Section~\ref{early} and the ladder formulation in Section~\ref{ladders} draw on the parallel work \cite{cs}. The applications to hyperspaces require the separate construction in Section~\ref{construction}.

\end{document}